\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[table]{xcolor}
\usepackage{booktabs,array,enumitem,caption,needspace,placeins,float}
\usepackage{tikz}
\definecolor{deep}{HTML}{263B55}
\definecolor{accent}{HTML}{305B53}
\definecolor{dimink}{HTML}{43576E}
\definecolor{pale}{HTML}{F3F5F6}
\definecolor{sky}{HTML}{EDF1F7}
\definecolor{edgeink}{HTML}{4C6075}
\definecolor{warn}{HTML}{874E36}
\definecolor{refblue}{HTML}{315987}
\usepackage[unicode,bookmarksnumbered,colorlinks=true,linkcolor=refblue,
            citecolor=accent,urlcolor=refblue]{hyperref}
\hypersetup{pdftitle={List 3-Coloring of P9-Free Graphs},
 pdfauthor={Mingyu Xiao},
 pdfsubject={A polynomial-time algorithm for graphs with no induced path on nine vertices},
 pdfkeywords={list coloring, induced paths, graph algorithms, 2-SAT}}
\newfloat{procedure}{tbp}{lop}
\floatname{procedure}{Algorithm}
\setlist{leftmargin=1.8em,topsep=4pt,parsep=0pt,itemsep=1.5pt}
\setlist[enumerate,1]{label=\textup{(\arabic*)}}
\allowdisplaybreaks[1]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\key}[1]{\par\Needspace{2\baselineskip}\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\algtitle}[1]{\par\Needspace{4\baselineskip}\smallskip
  \noindent\rule{\linewidth}{.4pt}\par\nobreak
  \noindent\textbf{#1}\par\nobreak}
\newcommand{\algend}{\par\nobreak\noindent\rule[.55em]{\linewidth}{.4pt}\par}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\PA}{\ensuremath{(\mathrm{P}_A)}}
\newcommand{\PB}{\ensuremath{(\mathrm{P}_B)}}
\newcommand{\sat}{\textnormal{2-SAT}}
\newcommand{\mainproc}{\textnormal{\textsc{Solve}}}
\newcommand{\boundproc}{\textnormal{\textsc{Cover}}}
\newcommand{\problem}[1]{{\normalfont\scshape #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\newpoly}{\textbf{P}$^{\ast}$}
\tikzset{wire/.style={draw=edgeink,line width=.7pt},
  ig/.style={circle,draw=edgeink,fill=white,minimum size=19pt,inner sep=1pt,line width=.6pt},
  bg/.style={rounded corners=1pt,draw=edgeink,fill=sky,minimum height=18pt,minimum width=23pt,inner sep=1pt,line width=.6pt}}
\begin{document}
\begin{center}
{\LARGE\bfseries A Polynomial-Time Algorithm for List 3-Coloring on \(P_9\)-Free Graphs\par}
\vspace{10pt}
{\large Mingyu Xiao\par}
\vspace{4pt}
{\normalsize School of Computer Science and Engineering\par
University of Electronic Science and Technology of China, Chengdu, China\par
myxiao@gmail.com\par}
\vspace{8pt}
\end{center}
\begin{abstract}
In \problem{List 3-Coloring}, vertices must receive colors from prescribed subsets of \(\{1,2,3\}\) such that adjacent vertices receive different colors. A graph is \(P_t\)-free if it contains no induced path on \(t\) vertices. The problem is polynomial-time solvable on \(P_7\)-free graphs and quasipolynomial-time solvable on \(P_t\)-free graphs for every fixed \(t>7\). Whether a deterministic polynomial-time algorithm exists for every fixed \(t\) remains open. We give such an algorithm for \(P_9\)-free graphs, settling the previously open cases \(t=8\) and \(t=9\).

Assigning color~3 to a vertex leaves only colors~1 and~2 for its neighbors. Each connected component of these neighbors has at most two proper colorings, and its coloring may constrain several components of the remaining graph. Using the absence of an induced \(P_9\), we recursively enlarge the two-color region and merge its components. We obtain polynomially many instances in which a constant number of these components collectively have a neighbor in every remaining component. We try their colorings and finish with local tests and \sat{}.

The result extends to graphs excluding a fixed disjoint union of paths, each on at most nine vertices, as an induced subgraph.
\end{abstract}
\section{Introduction}\label{sec:intro}

Deciding whether a graph is 3-colorable is NP-complete, yet many structural restrictions on the input graph lead to polynomial-time algorithms. An important line of research seeks to identify the restrictions under which coloring becomes tractable. We study restrictions specified by a single forbidden induced subgraph. For a fixed graph \(H\), a graph \(G\) is \emph{\(H\)-free} if no induced subgraph of \(G\) is isomorphic to \(H\). Let \(P_t\) denote the path on \(t\) vertices.

For a positive integer \(k\), let \([k]=\{1,\ldots,k\}\). We study the following version of coloring, which allows different sets of colors at different vertices.

\medskip
\noindent\fbox{\parbox{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}{%
\problem{List \(k\)-Coloring}\par
\textbf{Input.} A graph \(G=(V,E)\) and a list \(L(v)\subseteq[k]\) for each \(v\in V\).

\textbf{Task.} Find a proper list coloring, namely a map \(f:V\to[k]\) with \(f(v)\in L(v)\) for every \(v\in V\) and \(f(u)\ne f(v)\) for every \(uv\in E\), or report that none exists.}}
\medskip

Ordinary \problem{\(k\)-Coloring} is the special case in which every vertex has the full list \([k]\). The list version arises naturally in algorithms for ordinary coloring: whenever we fix a color at a vertex, that color becomes unavailable to its neighbors. For \(S\subseteq V(G)\), we write \(G[S]\) for the subgraph of \(G\) induced by \(S\).

The focus on induced paths is motivated by a more general complexity question. If \(H\) contains a cycle or an induced claw (a vertex with three pairwise nonadjacent neighbors), then \problem{3-Coloring} is NP-complete on \(H\)-free graphs~\cite{KMM+20,Jelinek}. The remaining candidates for tractability are \emph{linear forests}, that is, disjoint unions of paths. Every fixed linear forest is an induced subgraph of a sufficiently long path. Hence polynomial-time solvability of \problem{List 3-Coloring} on \(P_t\)-free graphs for every fixed \(t\) would complete the classification of both ordinary and list three-coloring on \(H\)-free graphs. Even \(P_4\)-free graphs can have arbitrarily large degrees, as witnessed by complete bipartite graphs.

\Needspace{6\baselineskip}
\subsection{The Main Result}

Randerath and Schiermeyer~\cite{RS} proved that \problem{3-Coloring} is polynomial-time solvable on \(P_6\)-free graphs, and Broersma et al.~\cite{BFGP} extended the result to lists. In 2018, Bonomo et al.~\cite{Bonomo} established polynomial-time solvability of \problem{List 3-Coloring} on \(P_7\)-free graphs, answering a question about ordinary three-coloring posed in 2002.

Two results established general upper bounds for arbitrary fixed \(t\). Groenland et al.~\cite{Groenland} showed that one can even count the proper list 3-colorings of an \(n\)-vertex \(P_t\)-free graph in time \(2^{O(\sqrt{tn\log n})}\), which is subexponential for fixed \(t\). Pilipczuk, Pilipczuk, and Rz\k{a}\.{z}ewski~\cite[Section~3.1]{PPR} then obtained a quasipolynomial-time algorithm for \problem{List 3-Coloring} with running time \(n^{O_t(\log^2 n)}\), where the hidden constant may depend on \(t\). Thus NP-completeness for any fixed \(t\) would imply quasipolynomial-time algorithms for all problems in NP. The question of polynomial-time solvability remained unresolved even for \(t=8\)~\cite{Jelinek,HLS}.

The question for each fixed \(t\) is distinct from obtaining a uniform polynomial exponent for all \(t\). Rz\k{a}\.{z}ewski~\cite{Rz} proved that ordinary \problem{3-Coloring} on \(P_t\)-free graphs is \(\mathrm W[1]\)-hard with respect to \(t\). Unless \(\mathrm{FPT}=\mathrm W[1]\), a running time of \(g(t)n^c\) with a computable function \(g\) and an absolute constant \(c\) is impossible. This still leaves room for polynomial-time algorithms whose exponents depend on \(t\).

Our main result extends the range of polynomial-time solvability from \(t=7\) to \(t=9\).

\begin{theorem}\label{thm:main}
There is a deterministic polynomial-time algorithm that, given a \(P_9\)-free graph \(G\) and a list \(L(v)\subseteq\{1,2,3\}\) for each vertex \(v\), either returns a proper list coloring or correctly reports that none exists.
\end{theorem}

In particular, Theorem~\ref{thm:main} resolves both outstanding eight-vertex cases in the classification of ordinary three-coloring identified by Jel\'{\i}nek et al.~\cite{Jelinek}. These were \(P_8\) and \(2P_4\), the latter being the disjoint union of two four-vertex paths. They gave a polynomial-time algorithm for the \(2P_4\)-free case when induced five-vertex cycles are also excluded. Both \(P_8\) and \(2P_4\) are induced subgraphs of \(P_9\), so our algorithm solves both cases even with lists.

Previous work also addressed forbidden linear forests with several components, including \(P_2+P_5\) and \(P_3+P_4\)~\cite{KMM+20} and \(P_6+rP_3\) for every fixed nonnegative integer \(r\)~\cite{CHSZ}. Here \(+\) denotes disjoint union and \(rP_3\) denotes \(r\) disjoint three-vertex paths. In Section~\ref{sec:forest}, we establish a general reduction: for a fixed nonempty linear forest \(H\), polynomial-time solvability of \problem{List 3-Coloring} on \(H\)-free graphs is equivalent to that on \(P_s\)-free graphs, where \(s\) is the order of the largest component of \(H\). Our algorithm therefore applies even to forbidden linear forests with more than nine vertices, provided each component has at most nine vertices. Combining Corollary~\ref{cor:forest} with the known hardness results gives a complete classification for all forbidden graphs on at most nine vertices.

\begin{cor}\label{cor:classification}
Let \(H\) be a fixed nonempty graph with at most nine vertices. Both \problem{3-Coloring} and \problem{List 3-Coloring} on \(H\)-free graphs are polynomial-time solvable if \(H\) is a linear forest and NP-complete otherwise.
\end{cor}

\Needspace{18\baselineskip}
\subsection{The Complexity Landscape}

Table~\ref{tab:landscape} places our result in the broader complexity landscape of coloring \(P_t\)-free graphs, for fixed values of the path order \(t\) and the number of colors \(k\).

\begin{table}[H]
\centering
\small
\setlength{\tabcolsep}{5.5pt}\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
&\multicolumn{4}{c}{Number of colors \(k\)}\\
\cmidrule(l){2-5}
Path order \(t\) & \(k\le 2\) & \(k=3\) & \(k=4\) & \(k\ge 5\)\\
\midrule
\(t\le 5\) & P / P & P / P & P / P & P / P\\
\(t=6\)    & P / P & P / P & P / NPC & NPC / NPC\\
\(t=7\)    & P / P & P / P & NPC / NPC & NPC / NPC\\
\(t=8\)    & P / P & \newpoly{} / \newpoly & NPC / NPC & NPC / NPC\\
\(t=9\)    & P / P & \newpoly{} / \newpoly & NPC / NPC & NPC / NPC\\
\(t\ge10\) & P / P & Q / Q & NPC / NPC & NPC / NPC\\
\bottomrule
\end{tabular*}
\caption{Complexity of coloring on \(P_t\)-free graphs for fixed \(t\) and \(k\). Each cell gives
\emph{ordinary coloring / list coloring}. P denotes a polynomial-time
algorithm, NPC denotes NP-completeness, and Q denotes a quasipolynomial
upper bound. Asterisks mark results established in this paper.}
\label{tab:landscape}
\end{table}

For \(k\le2\), testing bipartiteness and checking the lists suffice. Both problems are polynomial-time solvable on \(P_5\)-free graphs for every fixed \(k\)~\cite{Hoang,GPS}. For larger \(k\), NP-completeness occurs even when short paths are forbidden: Huang~\cite{Huang} proved hardness for \problem{5-Coloring} on \(P_6\)-free graphs and \problem{4-Coloring} on \(P_7\)-free graphs. These results extend to larger \(t\) by class inclusion and to larger \(k\) by adding universal vertices. The two versions differ at \(t=6\), \(k=4\), where ordinary coloring is polynomial-time solvable~\cite{CSZ} and list coloring is NP-complete~\cite{GPS}. With three colors, the first remaining open case for fixed \(t\) is now \(t=10\).

\subsection{Technical Perspective}

Consider the subgraph induced by a set of vertices restricted to colors 1 and 2. Each of its connected components has at most two proper colorings. Several components of the remaining graph may depend on the same two-color choice, so testing their individual colorability is insufficient. We study these interactions in an auxiliary graph, joining two remaining components whenever both have an edge to the same two-color component. The key observation is that, after local simplifications, certain configurations in this auxiliary graph would yield an induced \(P_9\) in the original graph. The resulting structural restrictions guide our recursive decomposition. To bound the size of the entire recursion tree, we use a measure based on the maximum number of pairwise nonadjacent vertices in the auxiliary graph. Section~\ref{sec:overview} illustrates the difficulties and presents the algorithm in detail.
\section{Algorithm Overview}\label{sec:overview}

When every vertex has at most two allowed colors, we can use \sat{}: represent each two-color choice by a Boolean variable and forbid equally colored endpoints of each edge. This gives a \emph{2-CNF formula} (a conjunctive normal form with at most two literals per clause), whose satisfiability can be decided in linear time~\cite{APT}. The challenge is to handle adjacent vertices that still have all three colors available.

Our algorithm has two stages. First, we recursively reorganize the graph until a constant number of connected subgraphs with lists contained in \(\{1,2\}\) collectively have a neighbor in every component outside the restricted part. We can try the colorings of this family because each connected subgraph has at most two. Second, we use the fixed colors to reduce the remaining constraints to polynomially many local coloring tests and \sat{} computations.

\subsection{Why Local Elimination Alone Is Insufficient}

The six-vertex tree in Figure~\ref{fig:edge} illustrates the difficulty. Each leaf has the list \(\{1,2\}\), whereas the lists of the adjacent vertices \(x\) and \(y\) are \(\{1,2,3\}\). A coloring \(f\) of the four leaves can be extended to \(x\) and \(y\) precisely when
\begin{equation}\label{eq:fork}
    \big(f(a_1)=f(a_2)\big)\ \lor\ \big(f(b_1)=f(b_2)\big).
\end{equation}
If neither equality holds, both internal vertices are forced to color 3. If one holds, its adjacent internal vertex can use the other color in \(\{1,2\}\) and the other internal vertex can use color 3.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[bg] (a) at (0,.49) {$a_1$};\node[bg] (b) at (0,-.49) {$a_2$};
\node[ig] (x) at (1.6,0) {$x$};\node[ig] (y) at (3.35,0) {$y$};
\node[bg] (c) at (4.95,.49) {$b_1$};\node[bg] (d) at (4.95,-.49) {$b_2$};
\draw[wire] (a)--(x)--(y)--(c) (b)--(x) (d)--(y);
\node[bg] at (7.1,.42) {$a_i$};\node[anchor=west,font=\small] at (7.62,.42) {List \(\{1,2\}\)};
\node[ig] at (7.1,-.42) {$x$};\node[anchor=west,font=\small] at (7.62,-.42) {List \(\{1,2,3\}\)};
\end{tikzpicture}
\caption{An edge with three-color lists can couple four two-color vertices through the disjunction of equalities in~\eqref{eq:fork}.}\label{fig:edge}
\end{figure}

Even with existentially quantified auxiliary variables, the relation in~\eqref{eq:fork} cannot be expressed by a 2-CNF formula. Represent the colors 1 and 2 by bits, in the order \(a_1,a_2,b_1,b_2\). The assignments \(0001\), \(1101\), and \(0100\) satisfy the relation, but their coordinatewise majority \(0101\) violates it. The satisfying assignments of any 2-CNF formula are closed under coordinatewise majority, even after projecting away auxiliary variables.

With \(q\) such edges, choosing which equality to impose for each edge may require \(2^q\) combinations. Moreover, the leaves can be shared by different edges, so the corresponding constraints may interact. The next five steps, summarized in Figure~\ref{fig:flow}, exploit the absence of induced paths on nine vertices to control these interactions.

\subsection{Stage I. Reducing Dependencies between Components}

\key{Step 1. Construct the two-color boundary}
Consider a connected instance. Choose a vertex \(s\), called the root, try each of its allowed colors, and rename the chosen color to 3. Its neighbors can now use only colors 1 and 2. Call these vertices the \emph{boundary} \(A\), and the other uncolored vertices the \emph{interior} \(W\). We aim to rule out induced paths \(a-u-v-w\) with \(a\in A\) and \(u,v,w\in W\). Any two such paths either intersect or have an edge between them, since otherwise their concatenation through \(s\) would form an induced \(P_9\).

Section~\ref{sec:branch} uses this pairwise intersection or adjacency property to enumerate polynomially many branches. Each retained branch fixes colors in a way that shortens at least one list or deletes a vertex on every such path. Every feasible coloring survives in some branch. A path can survive only a constant number of these rounds since its vertices have lists of size at most three. At the end, every component of the remaining interior is adjacent to some boundary component, after replacing the root when necessary.

\key{Step 2. Represent dependencies between connected components}
Call the connected components of \(G[A]\) the \emph{boundary components}, and those of \(G[W]\) the \emph{interior components}. Each boundary component is bipartite in a feasible instance and has at most two proper assignments of the colors 1 and 2. Say that a boundary component \(P\) \emph{covers} an interior component \(C\) if an edge joins them. Thus \(C\) and another interior component \(D\) may both depend on the same two-color choice if some \(P\) covers both.

Let \(J\) be the \emph{dependency graph} with one vertex for every interior component and an edge between two vertices precisely when a boundary component covers both. We say that \(J\) has an \emph{independent triple} if it has three pairwise nonadjacent vertices. Section~\ref{sec:structure} proves the following alternative after applying certain local reductions to a connected instance.
\begin{itemize}
\item If \(J\) has no independent triple, a constant number of boundary components cover all interior components. A family covering every member of a set of interior components is a \emph{cover} of that set; without qualification it covers the entire interior. We proceed to Step~4.
\item If \(J\) contains an independent triple, it has a vertex \(F\) adjacent to every other vertex of \(J\). The corresponding interior component, which we call a \emph{central component}, shares a boundary component with every other interior component. In this case we proceed to Step~3.
\end{itemize}

The alternative relies on two structural properties. The dependency graph has no induced \(P_4\) and no induced \(K_{3,2}\), where \(K_{3,2}\) is the complete bipartite graph with parts of size three and two. An induced \(P_4\) or \(K_{3,2}\) in \(J\), together with the properties enforced by the local reductions, would yield an induced \(P_9\) in the original graph.

\key{Step 3. Process the central component and merge boundary components}
We use the central component \(F\) to merge boundary components. A \emph{pattern} specifies the set \(Y\subseteq F\) receiving color 3. It moves the other vertices of \(F\) into the boundary with lists restricted to \(\{1,2\}\). Their colors remain undecided, so we can merge boundary components without enumerating their orientations.

If \(G[F]\) is complete tripartite, meaning that it consists of three nonempty independent sets with all edges between distinct sets present, we try the three choices of the part receiving color 3. Otherwise, call an edge of \(G[F]\) a \emph{covering edge} if its endpoints are collectively adjacent to every boundary vertex with a neighbor in \(F\). Assigning colors 1 and 2 to its endpoints forces all these boundary colors or gives a conflict. If the assignment extends to \(F\), we keep the endpoints in the boundary and remove the rest of \(F\). The merged boundary component covers the remaining interior. When \(G[F]\) is not complete tripartite, colorings in which no covering edge receives colors 1 and 2 give at most two patterns, by the connectivity argument in Section~\ref{sec:center}.

For each pattern, call the components not guaranteed to be covered by the newly merged boundary component the components \emph{missed} by the pattern. If their subgraph in the original \(J\) has no independent triple, we supplement the merged component by a constant-size cover of the missed components and continue to Step~4. Otherwise we recurse on the instance with \(F\) removed from the interior and repeat Step~2.

A recursive call may have several children; decreasing the number of interior components alone does not bound the total work. Section~\ref{sec:center} shows that independent sets of size at least three among the missed components of distinct recursive patterns are disjoint and can be united to form an independent set of the original dependency graph. If \(\alpha(J)\) denotes the size of a largest independent set in \(J\), the potential \(\max\{0,\alpha(J)-2\}\) therefore controls the total number of recursive calls. Section~\ref{sec:proof} formalizes this argument. The algorithm needs only to test for independent triples, which takes polynomial time.

\subsection{Stage II. Coloring an Instance with a Constant-Size Cover}

\key{Step 4. Fix the cover colors and simplify the remaining graph}
Suppose a cover consists of \(\ell\) boundary components, with \(\ell\) bounded by an absolute constant. We try each of their at most \(2^\ell\) feasible two-color assignments. A cover need only have one edge to each interior component, and hence fixing its colors may leave many vertices with all three colors available.

Remove the fixed components and delete their colors from their neighbors' lists. For one fixed boundary component \(T\), partition the interior into its neighbors \(B\) and the remaining vertices \(Z\). Let \(A\) now denote the remaining boundary. The lists in \(A\) are contained in \(\{1,2\}\), and those in \(B\) in either \(\{1,3\}\) or \(\{2,3\}\).

There are two overlapping decompositions of this graph. A \emph{row} is a connected component of \(G[A\cup Z]\), and a \emph{column} is a connected component of \(G[B\cup Z]\). Every vertex of \(Z\) belongs to exactly one row and one column (Figure~\ref{fig:rows}). A row with no edge to \(B\) is a separate subproblem that requires one fewer fixed component. In the remaining rows, Section~\ref{sec:cover} eliminates all components of \(G[Z]\) that contain an edge and many of its isolated vertices. The eliminations record the constraints required to reconstruct a coloring. We are left with two-color vertices in \(A\cup B\) and an independent set \(X\subseteq Z\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\filldraw[draw=deep!50,fill=sky,rounded corners=1pt] (0,0) rectangle (8.4,1.36);
\filldraw[draw=deep!50,fill=black!4,rounded corners=1pt] (4.9,0) rectangle (13.3,1.36);
\filldraw[draw=deep!65,fill=deep!13,rounded corners=1pt] (4.9,0) rectangle (8.4,1.36);
\node at (2.45,.68) {\shortstack[c]{Remaining boundary \(A\)\\\(\{1,2\}\)}};
\node at (6.65,.68) {\shortstack[c]{Interior \(Z\)\\one row, one column}};
\node at (10.85,.68) {\shortstack[c]{Neighbors \(B\) of \(T\)\\\(\{1,3\}\) or \(\{2,3\}\)}};
\draw[wire] (0,-.14)--(0,-.24)--(8.4,-.24)--(8.4,-.14);
\draw[wire] (4.9,1.50)--(4.9,1.60)--(13.3,1.60)--(13.3,1.50);
\node[font=\footnotesize,anchor=north] at (4.2,-.27) {Rows are components of \(G[A\cup Z]\)};
\node[font=\footnotesize,anchor=south] at (9.1,1.62) {Columns are components of \(G[B\cup Z]\)};
\end{tikzpicture}
\caption{The row and column decompositions use the same set \(Z\). Vertex sets in the two decompositions can overlap in several vertices.}
\label{fig:rows}
\end{figure}

\key{Step 5. Coordinate the remaining color choices}
For every \(x\in X\), the lists of its neighbors in \(A\) and \(B\) are contained in two respective pairs \(\{1,2\}\) and \(\{d,3\}\), for \(d\in\{1,2\}\). The color \(d\) common to these pairs is the \emph{shared color}. The algorithm groups the relevant two-color vertices of each row into a \emph{row block}, and similarly groups those of each column into a \emph{column block}. The precise grouping accounts for equality and inequality constraints left by the eliminations. A block is \emph{active} if one of its vertices adjacent to \(X\) receives the shared color.

Two blocks can interact if they share a neighbor in \(X\) or have an edge between them. Section~\ref{sec:match} proves that in a feasible coloring each active block interacts with at most one other active block. This gives three types of local coloring tests, for an inactive block, an active block with no active neighbor, and a pair of interacting active blocks. Each successful test stores a local coloring.

It remains to choose mutually compatible tests. For each block \(U\), introduce a Boolean \emph{activity variable} \(z_U\) indicating whether \(U\) is active. Although the matching property naturally gives constraints on three variables, Section~\ref{sec:sat} constructs a 2-CNF formula containing necessary conditions on these choices. A satisfying assignment need not represent a proper list coloring. The key is that one with an inclusion-minimal set of active blocks (no proper subset is attainable) can be converted into a proper list coloring. Such an assignment is found by repeatedly testing whether an activity variable can be set to false while preserving satisfiability. Combining the saved local colorings and reversing the eliminations completes the construction.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.93cm,
 box/.style={text centered,inner xsep=4pt,inner ysep=5pt,draw=deep!65,fill=sky!60,rounded corners=1pt,text=black,font=\small,minimum height=1.12cm},
 wide/.style={box,text width=12.9cm},
 half/.style={box,text width=5.75cm,minimum height=1.6cm},
 leaf/.style={fill=black!3},
 link/.style={draw=edgeink,line width=.85pt,->,>=stealth,rounded corners=2pt},
 lbl/.style={font=\footnotesize,text=black,inner sep=2pt,fill=white}]
\node[wide] (start) at (6.65,0) {\textbf{1. Construct the two-color boundary}\quad (\S\ref{sec:branch})\\
Eliminate paths from the boundary into the interior.};
\node[wide] (red) at (6.65,-1.83) {\textbf{2. Reduce the graph and construct \(J\)}\quad (\S\ref{sec:structure})\\
Does the dependency graph have an independent triple?};
\node[half] (cent) at (3.14,-4.05) {\textbf{3. Process a central component}\\(\S\ref{sec:center})\\
Try covering edges\\and color-3 patterns.};
\node[half,leaf] (bound) at (10.16,-4.05) {\textbf{Find a constant-size cover}\\(\S\ref{sec:structure})\\
Cover the remaining interior.};
\node[half] (pat) at (3.14,-6.55) {\textbf{Test a pattern}\\Do the missed components\\contain an independent triple?};
\node[half,leaf] (cov) at (10.16,-6.55) {\textbf{4. Fix the cover and simplify}\\(\S\ref{sec:cover})\\
Separate rows and simplify.};
\node[wide,leaf] (sat) at (6.65,-8.85) {\textbf{5. Select compatible local colorings}\quad (\S\ref{sec:match}--\ref{sec:sat})\\
Use local tests and 2-SAT to choose an inclusion-minimal active set.};
\node[wide,fill=white] (done) at (6.65,-10.55) {\textbf{Reconstruct the original coloring}\\
Combine solutions and reverse the recorded reductions.};
\draw[link] (start)--(red);
\draw[link] (cent.north |- red.south)-- node[lbl]{Yes} (cent.north);
\draw[link] (bound.north |- red.south)-- node[lbl]{No} (bound.north);
\draw[link] (cent)--node[lbl]{Pattern} (pat);
\draw[link] (5.2,-4.95)--(5.2,-5.27)--node[lbl]{Successful edge test} (8.25,-5.27)--(8.25,-5.69);
\draw[link] (bound)--(cov);
\draw[link] (pat.east)--node[lbl]{No} (cov.west);
\draw[link] (pat.west)--(-.62,-6.55)--(-.62,-1.83)--(red.west);
\node[lbl,rotate=90] at (-.62,-4.15) {Yes\quad Recurse on smaller interior};
\draw[link] (cov.south)--(10.16,-7.8)--(6.65,-7.8)--(sat.north);
\draw[link] (sat)--(done);
\end{tikzpicture}
\caption{The five steps of the algorithm. For a pattern whose missed components contain no independent triple, Step 3 supplements the merged component by a constant-size cover. Step 4 may also recurse on separate rows with fewer fixed components. The tests are repeated over the corresponding color choices, and a branch is successful if its subproblems all admit colorings.}
\label{fig:flow}
\end{figure}

\key{Why the running time is polynomial}
Step~1 uses a constant number of rounds of polynomial-size branching. Steps~2--3 either find a constant-size cover or give recursive subproblems whose total potential does not increase. In Step~4, the number of fixed components decreases on every recursive call and is initially bounded by a constant. The local tests and \sat{} computations of Step~5 take polynomial time. The detailed proof of Theorem~\ref{thm:main} is given in Section~\ref{sec:proof}. Algorithms~\ref{alg:solve} and~\ref{alg:cover} summarize the procedures in Sections~\ref{sec:center} and~\ref{sec:sat}, respectively.
\section{Preliminaries}\label{sec:outline}

Throughout the proof, graphs are finite and simple and the palette is \(\{1,2,3\}\). We collect the notation and operations used in the algorithm.

\key{Graph notation}
For \(G=(V,E)\) and \(S\subseteq V\), write \(G[S]\) for the subgraph induced by \(S\) and \(G-S=G[V\setminus S]\). We identify a connected component with its vertex set. The open neighborhood \(N(S)\) consists of the vertices in \(V\setminus S\) adjacent to a vertex of \(S\). Write \(N[S]=S\cup N(S)\) and \(N_U(S)=N(S)\cap U\), omitting braces for singleton arguments. We write \(\alpha(G)\) for the independence number of \(G\), the maximum cardinality of a set of pairwise nonadjacent vertices, and set \(\alpha(\varnothing)=0\). We use path length to count edges and path order to count vertices.

Two sets \emph{touch} if they intersect or if an edge joins them. A vertex touches a set if its singleton touches the set. A vertex is \emph{complete to} a set if it is adjacent to every vertex in that set. Two disjoint sets are complete (respectively, \emph{anticomplete}) to each other if all (respectively, none of) the edges between them are present. A set is \emph{monochromatic} in a coloring if all its vertices receive the same color.

\key{List propagation}
An empty list makes the instance infeasible. If \(L(v)=\{c\}\), assign color \(c\) to \(v\), delete \(c\) from the lists of its neighbors, and delete \(v\). We use \emph{propagation} to mean exhaustively applying this operation, reporting a contradiction if an empty list occurs. The surviving vertices are called \emph{uncolored vertices}. All have lists of size two or three. We save the fixed colors for reconstruction. In certain later reductions we explicitly postpone propagation or retain vertices with singleton lists to preserve the connections they provide.

\key{Two-color constraints}
A vertex whose list has size at most two can be represented by a Boolean variable or a fixed value. The clause \((u\ne i)\lor(v\ne j)\) forbids a pair of Boolean choices assigning colors \(i,j\) to vertices \(u,v\). Unary and binary constraints on such choices can therefore be written in 2-CNF. Solving the formula by \sat{} yields a proper list coloring if all edge constraints are included. In a reduced instance, a \emph{feasible coloring} respects its lists, surviving edges, and all recorded constraints.

For vertices choosing from the same color pair, a requirement of equal or distinct colors specifies the exclusive-or of their corresponding bits. We call these \emph{parity constraints}. Form a graph with one vertex for every choice and an edge for every such constraint. Within each connected component of this graph, fixing any vertex's bit determines all other bits. A traversal detects any contradiction, and checking the two possible starting bits against the lists gives at most two valid assignments.

\key{Instances with a two-color boundary}
The construction of Section~\ref{sec:branch} produces instances with a partition \(V=A\mathbin{\dot\cup} W\) satisfying the following properties.
\begin{itemize}
\item For every \(a\in A\), \(L(a)\subseteq\{1,2\}\).
\item Every connected component of \(G[W]\) touches \(A\).
\item There is no induced path \(a-u-v-w\) with \(a\in A\) and \(u,v,w\in W\).\hfill\PA{}
\end{itemize}
Following Section~\ref{sec:overview}, we call \(A\) the boundary and \(W\) the interior, and write \(\mathcal{A}\) and \(\mathcal{C}\) for the sets of connected components of \(G[A]\) and \(G[W]\), respectively. We check that every boundary component is bipartite. For a connected bipartite graph and a specified pair of colors, an \emph{orientation} is one of the two proper assignments of these colors to its bipartition classes (including the two choices for an isolated vertex). It is feasible if it respects all lists. For a boundary component, the specified pair is \(\{1,2\}\).

\key{Incidence and dependency graphs}
For \(C\in\mathcal{C}\), let \(\Gamma(C)=\{P\in\mathcal{A}:P\text{ touches }C\}\) be the set of boundary components that cover \(C\). More generally, for a nonempty set \(U\subseteq W\), let \(\Gamma(U)\) consist of the boundary components touching \(U\), and write \(\Gamma(x)=\Gamma(\{x\})\) for \(x\in W\). We use two graphs to describe the relations between these components.
\begin{itemize}
\item The \emph{incidence graph} \(I\) is bipartite with parts \(\mathcal{A},\mathcal{C}\), and \(PC\in E(I)\) if \(P\in\Gamma(C)\).
\item The \emph{dependency graph} \(J\) has vertex set \(\mathcal{C}\), with \(CD\in E(J)\) for distinct \(C,D\) if \(\Gamma(C)\cap\Gamma(D)\ne\varnothing\).
\end{itemize}
Thus \(J\) connects two interior components precisely when they share a neighbor in \(I\). When discussing independent sets in \(J\), their vertices represent interior components of the original graph. We will use these two auxiliary graphs together to exploit the exclusion of an induced \(P_9\).
\section{Constructing a Two-Color Boundary}\label{sec:branch}

We construct instances with a two-color boundary satisfying \PA{} by
branching on vertex colors. Our main tool is a branching lemma for
families of small vertex sets, which will also be used in Section~\ref{sec:cover}.

\subsection{Branching on Small Sets That Pairwise Touch}

After propagation, every remaining vertex has at least two available colors.
A branch fixes some colors and propagates again; it \emph{makes progress on}
a nonempty set \(T\) if it deletes a vertex of \(T\) or strictly shortens the list of a vertex of \(T\).

\begin{lemma}[Simultaneous progress on small sets]\label{lem:game}
Let \(G\) be \(P_9\)-free and let \(\mathcal{F}\) be a nonempty family of sets of
one to five uncolored vertices. Suppose that the members of \(\mathcal{F}\) pairwise
touch. A deterministic polynomial-time algorithm produces polynomially
many branches with the following properties.
\begin{enumerate}
\item Each branch only fixes colors and propagates. Every proper list
coloring of the original instance agrees with at least one retained branch.
\item Each retained branch makes progress on every member of \(\mathcal{F}\).
\end{enumerate}
\end{lemma}

\begin{proof}
Consider the \(0\)-\(1\) matrix \(M\) with rows indexed by pairs
\((v,c)\) for \(c\in L(v)\) and columns indexed by \(T\in\mathcal{F}\). Define
\[
 M(v,c,T)=
 \ind\big[\,v\in T\ \text{or some }w\in T\cap N(v)
                    \text{ satisfies } c\in L(w)\,\big].
\]
An entry of one indicates progress on \(T\), unless propagation finds a contradiction.

Fix a proper list coloring \(f\) for the analysis. Write \(M_f\) for
the submatrix with just the rows \((v,f(v))\). We use two kinds of
samples. A sample of rows should hit every column. A sample of columns
should keep the frequency of ones low on every row of \(M_f\).
The algorithm enumerates both kinds without knowing \(f\).

\key{Counting traces}
Let \(h\le5\) be an upper bound on the size of a member of \(\mathcal{F}\).
A \emph{trace} of a set on \(X\) is its intersection with \(X\).
A family \emph{shatters} \(X\) if every subset of \(X\) occurs as a trace.
We identify rows and columns with the sets of positions of their ones.

Between two distinct color classes of \(f\), the neighborhoods of
vertices in the first cannot shatter four vertices \(w_1,\ldots,w_4\)
in the second. Otherwise the traces
\[
 \{w_1\},\quad\{w_1,w_2\},\quad\{w_2,w_3\},\quad
 \{w_3,w_4\},\quad\{w_4\}
\]
give five vertices that alternate with the four \(w_i\) on an induced
\(P_9\). By Sauer's lemma~\cite{Sauer}, the number of traces on \(b\)
vertices of the second class is at most
\(R(b)=\sum_{i=0}^3\binom bi\le(b+2)^3/6\).
For a vertex of a prescribed color, only the other two color classes
contribute. On any \(m\) vertices the number of neighborhood traces is thus at most
\[
 B(m)=\frac{(m+4)^6}{2304},
 \qquad\text{since }\quad
 R(b)R(b')\le B(m)\quad\text{if } b+b'\le m.
\]
Consequently the numbers of distinct rows on \(m\) columns and of
distinct columns on \(m\) rows of \(M_f\) are bounded, respectively, by
\[
 P_R(m)=hm+3B(hm),\qquad
 P_C(m)=\bigl(1+m+9B(m)\bigr)^h.
\]
Indeed, in the first count at most \(hm\) row vertices occur in the
union of the columns. For any other row, its color and neighborhood
trace on the union suffice. In the second count, each vertex of a
column either occurs among the row vertices (at most \(m\) choices)
or contributes a set of ones determined by its color, its neighborhood
trace and its list. There are three colors and at most three lists of
size at least two containing a given color. Take the union of the
contributions, allowing empty positions.

\key{Finding a branch consistent with \(f\)}
Apply the minimax alternative in Appendix~\ref{app:sampling} to \(M_f\)
with \(0<\delta<1/(2h)\). We use sample lengths \(s,t\) meeting the
two bounds in Appendix~\ref{app:sampling}, with \(t=2ha\) for a
positive integer \(a\). Appendix~\ref{app:degree} gives explicit choices for the main algorithm.

\smallskip\noindent\textbf{Case 1. Sampling vertex colors.}
There is a distribution on the rows of \(M_f\) under which each column
has mass at least \(\delta\). The first sampling bound with \(P_C\)
gives \(s\) rows hitting every column. Enumerate all sequences of \(s\)
vertex--color pairs, fix the indicated colors and propagate. The chosen
rows give a branch consistent with \(f\) that makes progress on every
member of \(\mathcal{F}\).

\smallskip\noindent\textbf{Case 2. Sampling small sets.}
There is a distribution on the columns under which each row of \(M_f\)
has mass less than \(\delta\). The second sampling bound with \(P_R\)
gives a sequence of \(t\) columns in which every row of \(M_f\)
has fewer than \(a\) ones.

Enumerate all sequences of \(t\) columns. For each sequence compute the
fraction \(\widehat p_{v,c}\) of ones in \emph{every} row of \(M\).
A color passes at \(v\) if \(\widehat p_{v,c}<1/(2h)\). Discard the
sequence if some vertex has no passing color. Fix every vertex with a
unique passing color to that color, making all decisions before propagation.
For the sequence guaranteed above, \(f(v)\) passes at every \(v\).

In fact, every member contains a fixed vertex. Let \(\widehat d_v\)
be the fraction of sampled sets meeting \(N[v]\). For distinct
\(c,c'\in L(v)\),
\begin{equation}\label{eq:d}
       \widehat d_v\le \widehat p_{v,c}+\widehat p_{v,c'} .
\end{equation}
A set containing \(v\) contributes to both rows, and the list of any
neighbor of \(v\) meets \(\{c,c'\}\). Thus an unfixed vertex, having
two passing colors, satisfies \(\widehat d_v<1/h\). If \(S\in\mathcal{F}\)
contained only unfixed vertices, every sampled set would touch \(S\),
giving \(1\le\sum_{v\in S}\widehat d_v<1\).

\key{Verification and running time}
Discard a branch if it produces a conflict or fails to make progress on any member. Each branch solution extends to the original instance, and
the argument for \(f\) proves that every solution survives. Both
enumerations have polynomial size since their lengths are constant
and \(|\mathcal{F}|=O(n^h)\). Infeasible instances use the same lengths.
\end{proof}

\subsection{Choosing and Replacing the Root}

We now use Lemma~\ref{lem:game} to construct the boundary. After propagation,
process connected components independently. In a nonempty component choose
a vertex \(s\), the \emph{root}, and branch on its list. In each branch fix
\(s\), rename its color to \(3\) (record the inverse permutation), and
propagate. Retain the original adjacencies to \(s\).

Consider the vertex sets of induced paths \(a-u-v-w\) on uncolored
vertices with \(a\in N(s)\) and \(u,v,w\notin N[s]\). Any two such sets
touch, or their paths joined through \(s\) would induce a \(P_9\).
While the family is nonempty, apply Lemma~\ref{lem:game}, updating it in
each retained branch. Initially \(a\) has at most two colors, so at most three
vertices of the path have three colors. Every surviving path loses
one or more three-color lists per round, since a list of size one
triggers propagation. No new path arises under vertex deletion.
Thus four rounds suffice.

In each remaining connected component \(H\), set
\[
              A=V(H)\cap N(s),\qquad W=V(H)\setminus A .
\]
If \(A\ne\varnothing\), its lists are contained in \(\{1,2\}\), each
interior component touches \(A\) by connectivity, and the elimination of
the paths gives \PA{}. If \(W\) is empty, checking the two possible
orientations of the boundary component suffices.

If \(A=\varnothing\), take a shortest path from \(s\) to \(H\) in the
connected graph at the start of the root step (including \(s\)).
Its last vertex \(s'\) before \(H\) was fixed during the step, as an
uncolored neighbor would belong to \(H\). Repeat the construction on
\(H\) with \(s'\) as the external root, permuting the known root color and
current lists together. These lists already reflect all previously fixed colors.

Maintain an induced path ending at the current root, with all earlier
vertices outside and without neighbors in the current working graph.
Initially the path consists of \(s\) alone. At each replacement, append
the segment of the chosen shortest path from \(s\) to \(s'\), without duplicating \(s\). Its new vertices belonged to the working graph at
the start of the step, and no vertex before \(s'\) has a neighbor in \(H\)
by shortestness. Thus the invariant holds. Each replacement adds at least
one vertex to the path, whose order is at most eight. The number of root
steps per chain is therefore constant, each with polynomially many branches.
Within a branch, solve and combine the connected components separately
without enumerating tuples of solutions.
\section[The structure of the dependency graph]{Local Reductions and the Structure of the Dependency Graph}\label{sec:structure}

We first simplify the instance by removing or absorbing certain interior components into the boundary. These reductions enable us to derive strong restrictions on the dependency graph \(J\), and hence determine the next algorithmic step.

Throughout this section and Section~\ref{sec:center}, retain vertices of \(A\) even with singleton lists, so reductions may merge boundary components but never split them. Reject if any boundary component is not bipartite or has no list-consistent orientation.

\subsection{Extending a Coloring Across a Connected Set}

A nonempty vertex set \(D\) is a \emph{module} of a graph if every vertex outside \(D\) is either complete to \(D\) or has no neighbor in \(D\).
A module is \emph{proper} if it is strictly contained in the vertex set.
When all external colors are fixed, the following extension test requires a restriction on paths starting at just one external neighbor.

\begin{lemma}[Extension from fixed neighbors]\label{lem:extension}
Let \(C\) be a nonempty connected vertex set.
Suppose that some \(a\in N(C)\) starts no induced path \(a-u-v-w\) with \(u,v,w\in C\).
Set \(U=N_C(a)\). Every component of \(G[C\setminus U]\) is a module of \(G[C]\).
Given a proper list coloring of \(N(C)\), we can decide in polynomial time whether it extends to \(C\) and construct an extension if one exists.
\end{lemma}
\begin{proof}
Let \(D\) be a component of \(G[C\setminus U]\).
If \(u\in U\) has both a neighbor and a nonneighbor in \(D\), connectivity
gives an edge \(vw\) of \(G[D]\) with \(uv\in E\) and \(uw\notin E\).
Then \(a-u-v-w\) is an induced path. Thus each \(u\in U\) is complete or
has no neighbor in \(D\), proving that \(D\) is a module of \(G[C]\).

Delete the colors of external neighbors from the lists in \(C\),
rejecting if a list becomes empty. Every vertex of \(U\) now has at most
two choices. For a component \(D\) containing an edge, \(X_D=N_U(D)\) is
nonempty by connectivity and complete to \(D\).
All of \(X_D\) must use the third color, distinct from those of an edge of
\(G[D]\). For each possible common color \(\gamma\), test and store a
list-consistent coloring of \(D\) with the other two colors using \sat{}, if one exists.
Delete \(D\), impose equality constraints on \(X_D\), and restrict their
common color to successful choices.

For a singleton \(D=\{v\}\) with all three colors still available, assign
\(v\) the color of \(a\) and delete it: every neighbor in \(C\) belongs to
\(U\) and avoids this color, while the updated list handles external
neighbors. Keep all other singletons.
All remaining lists have size at most two, so \sat{} tests the retained
edge, equality and list constraints, which every extension must satisfy.
A solution extends independently to the removed components using the
stored colorings.
\end{proof}

\subsection{Absorbing Interior Components into the Boundary}\label{sec:absorb}

For a singleton interior component \(C=\{u\}\), assign color \(3\) to \(u\) and delete it
if \(3\in L(u)\), since all its neighbors are in \(A\) and avoid color \(3\).
Otherwise move \(u\) into \(A\), retaining its list and edges.

The second reduction applies when \(C\) contains an edge and each \(P\in\Gamma(C)\) contains a vertex complete to \(C\).
All boundary vertices complete to \(C\) must have a common color
\(\gamma\in\{1,2\}\), as each is adjacent to both endpoints of an edge.
Each \(\gamma\) determines at most one orientation of each \(P\in\Gamma(C)\).
Check consistency with the lists and all vertices complete to \(C\), then
use Lemma~\ref{lem:extension} and \PA{} to test extension to \(C\).
Let \(\Delta_C\subseteq\{1,2\}\) contain the successful choices, storing
their orientations and extensions. Reject if \(\Delta_C=\varnothing\).

As \(C\) contains an edge, any saved extension has a vertex \(u\in C\)
colored \(1\) or \(2\). Delete \(C\setminus\{u\}\), move \(u\) into \(A\),
and replace its list by
\begin{equation}\label{eq:surrogate}
                 L'(u)=\{3-\delta:\delta\in \Delta_C\}.
\end{equation}
Here \(3-\delta\) is the other color in \(\{1,2\}\).
The new list records which boundary orientations are possible and need not be contained in the original list of \(u\).

\begin{prop}[Correctness of the replacement]\label{prop:absorb}
The second reduction preserves feasibility. From any solution of the reduced instance we can recover a solution of the original instance in polynomial time.
\end{prop}
\begin{proof}
In the selected extension, all boundary neighbors of \(u\) use the common
color because they avoid its color and include a vertex complete to \(C\).
If the other common color also succeeds, all orientations in \(\Gamma(C)\)
reverse. Hence for either successful \(\delta\), these neighbors have
color \(\delta\) in the corresponding orientations. Any original solution
with common color \(\delta\) thus gives a reduced solution by assigning
\(u\) color \(3-\delta\) and preserving all colors outside \(C\).

Conversely, the reduced color \(3-\delta\) at \(u\) forces color \(\delta\)
on every vertex complete to \(C\), determining every stored orientation
in \(\Gamma(C)\). Restore the saved coloring of \(C\), possibly changing
the color of \(u\); its boundary neighbors have the prescribed colors and
it has no neighbor in any other original interior component.
\end{proof}

Apply the rules and check boundary orientations until neither rule applies.
Each removes an interior component, preserves the induced graph on
surviving vertices, and moves only vertices without neighbors in the
remaining interior into \(A\). Thus \PA{} and boundary coverage persist.
Every remaining \(C\in\mathcal{C}\) contains an edge and satisfies
\begin{equation}\label{eq:end}
  \text{some }R\in\Gamma(C)\text{ contains no vertex complete to }C.
\end{equation}
We use this condition to extend paths at their ends.

\subsection{Forbidden Induced Subgraphs of the Dependency Graph}

Suppose \(D_1,\ldots,D_\ell\) are pairwise disjoint nonempty connected
sets, with edges between sets exactly when their indices are consecutive.
A shortest \(D_1\)-to-\(D_\ell\) path in their union is induced and visits
every set, so has order at least \(\ell\).
Applying this observation to an induced path in \(I\) shows that \(I\) is
\(P_9\)-free.

We strengthen the observation using~\eqref{eq:end}, allowing the internal
sets to be parts of interior components for use in Section~\ref{sec:center}.

\begin{prop}[Extending a path at both ends]\label{prop:ends}
After the local reductions, let \(C,D\in\mathcal{C}\) be nonadjacent in \(J\).
Let \(U,V\subseteq W\) be nonempty connected sets such that \(C,U,V,D\) lie in four distinct interior components.
If
\[
        \Gamma(C)\cap\Gamma(V)=\Gamma(D)\cap\Gamma(U)=\varnothing,
\]
then no boundary components \(P,Q,S\) make consecutive sets touch in the sequence
\[
                     C,\ P,\ U,\ Q,\ V,\ S,\ D .
\]
\end{prop}
\begin{proof}
Suppose such a sequence exists. Choose \(P\in\Gamma(C)\cap\Gamma(U)\)
with no vertex complete to \(C\) whenever possible, and choose
\(S\in\Gamma(V)\cap\Gamma(D)\) symmetrically, keeping \(Q\) fixed.
The hypotheses make the boundary components distinct and nonconsecutive
sets non-touching. A shortest \(C\)-to-\(D\) path in their union has order
at least seven. Its second vertex \(z\) is in \(P\), and by shortestness
no later vertex has a neighbor in \(C\).

If \(z\) is not complete to \(C\), connectivity gives an edge \(yx\) in \(G[C]\) with \(zx\in E\) and \(zy\notin E\).
Replace the initial two vertices by \(y-x-z\).
If \(z\) is complete to \(C\), choose \(R\) as in~\eqref{eq:end} for \(C\).
Our preference when choosing \(P\) ensures that \(R\) does not touch \(U\).
The hypotheses also preclude edges from \(R\) to \(V\) or \(D\),
so \(R\) differs from \(P,Q,S\).
Choose adjacent \(r\in R\) and \(x\in C\), and replace the initial two vertices by \(r-x-z\).
In both cases we gain a vertex without introducing a chord.

Extend symmetrically at \(D\). If both extensions use extra boundary
components, these are distinct (\(\Gamma(C)\cap\Gamma(D)=\varnothing\))
and neither touches the opposite interior component. Thus we obtain an
induced path of order at least nine, a contradiction.
\end{proof}

\begin{lemma}[Two forbidden induced subgraphs]\label{lem:J}
After the reductions of Section~\ref{sec:absorb}, the dependency graph \(J\) is \((P_4,K_{3,2})\)-free, where \(K_{3,2}\) is complete bipartite with parts of sizes three and two.
\end{lemma}
\begin{proof}
If \(J\) contains an induced \(K_{3,2}\), order its five vertices
alternately by side, starting on the larger side, and insert a common
boundary component between each consecutive pair. Each inserted component
covers at most one vertex per side, so the four are distinct and cover
only their intended neighbors among the five. This induces a \(P_9\) in
\(I\), a contradiction.

If \(C-F-H-D\) is an induced \(P_4\) in \(J\), apply
Proposition~\ref{prop:ends} with \(U=F\) and \(V=H\), inserting a common
boundary component for each consecutive pair (Figure~\ref{fig:lift}).
Again we obtain a contradiction.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.28cm,y=1cm]
\node[anchor=east,font=\small] at (-.55,1.12) {Dependency graph \(J\)};
\node[anchor=east,font=\small] at (-.55,0) {Incidence graph \(I\)};
\foreach \x/\n in {0/C,2/F,4/H,6/D}{
\node[ig] (t\x) at (\x,1.12) {$\n$};
\node[ig] (b\x) at (\x,0) {$\n$};
}
\foreach \x/\n in {1/P,3/Q,5/S}{\node[bg] (b\x) at (\x,0) {$\n$};}
\draw[wire] (t0)--(t2) (t2)--(t4) (t4)--(t6);
\foreach \x/\y in {0/1,1/2,2/3,3/4,4/5,5/6}{\draw[wire] (b\x)--(b\y);}
\draw[thin,dotted,edgeink] (t0)--(b0) (t2)--(b2) (t4)--(b4) (t6)--(b6);
\end{tikzpicture}
\caption{An induced \(P_4\) in \(J\) gives a path through seven sets in \(I\). Condition~\eqref{eq:end} supplies an extra vertex at each end in the original graph.}\label{fig:lift}
\end{figure}

\subsection{A Constant-Size Cover or a Central Component}

A collection of boundary components \emph{covers} \(\mathcal{U}\subseteq\mathcal{C}\)
if each member of \(\mathcal{U}\) touches some component in the collection.
We bound the cover size directly, since it controls the depth of the
second stage of the algorithm.

\begin{lemma}[Constant-size cover]\label{lem:small}
After the reductions of Section~\ref{sec:absorb}, if
\(\alpha(J[\mathcal{U}])\le2\), we can cover \(\mathcal{U}\) with at most \(k_0=16\)
boundary components in polynomial time.
\end{lemma}
\begin{proof}
The complement of \(J[\mathcal{U}]\) is triangle-free and \(P_4\)-free by
Lemma~\ref{lem:J}, since \(P_4\) is self-complementary. It is bipartite,
as a shortest odd cycle would be induced and have length at least five.
Thus \(\mathcal{U}\) splits into at most two cliques of \(J\).
We show that each clique has a cover of size at most eight.

Let \(\mathcal B\) be a minimum cover of a clique \(\mathcal Q\).
Suppose \(|\mathcal B|\ge9\) and choose three disjoint triples
\(\mathcal B_1,\mathcal B_2,\mathcal B_3\) in \(\mathcal B\). Put
\[
 \mathcal Q_i=\{C\in\mathcal Q:
       \varnothing\ne\Gamma(C)\cap\mathcal B\subseteq\mathcal B_i\}.
\]
At least three boundary components are needed to cover \(\mathcal Q_i\), since otherwise we could
replace the triple \(\mathcal B_i\). Among all choices of \(C,D\) from
distinct groups choose a pair minimizing
\(|\Gamma(C)\cap\Gamma(D)|\). Relabel so that \(C\in\mathcal Q_1\),
\(D\in\mathcal Q_2\), and choose \(P\in\Gamma(C)\cap\Gamma(D)\).

Consider the nonempty family of \(E\in\mathcal Q_3\) missed by \(P\).
For each such \(E\) put
\[
 X_E=\Gamma(E)\cap(\Gamma(C)\setminus\Gamma(D)),\qquad
 Y_E=\Gamma(E)\cap(\Gamma(D)\setminus\Gamma(C)).
\]
Both sets are nonempty. For example, if \(X_E=\varnothing\), then
\(\Gamma(C)\cap\Gamma(E)\) is contained in \(\Gamma(C)\cap\Gamma(D)\)
and misses \(P\), contrary to minimality.

We claim that for any two members \(E,F\) of this family,
\[
           X_E\setminus X_F\ne\varnothing\quad\Longrightarrow\quad
           Y_F\subseteq Y_E.
\]
Otherwise choose \(Q\in X_E\setminus X_F\) and \(R\in Y_F\setminus Y_E\).
If \(E,F\) have no common neighbor in \(\mathcal B_3\), choose their
respective neighbors \(S_E,S_F\) there. Then
\[
             S_E-E-Q-C-P-D-R-F-S_F
\]
is an induced \(P_9\) in \(I\). If they share \(S\in\mathcal B_3\),
choose \(S_C\in\mathcal B_1\cap\Gamma(C)\) and
\(S_D\in\mathcal B_2\cap\Gamma(D)\). Now
\[
             S_C-C-Q-E-S-F-R-D-S_D
\]
is an induced \(P_9\) in \(I\). In both paths the group definitions
exclude extra incidences at the chosen members of \(\mathcal B\),
and the choices of \(P,Q,R\) exclude all other chords. This proves the claim.

Choose \(E\) minimizing \(|X_E|\). If \(X_E\subseteq X_F\) for every
\(F\), any member of \(X_E\) covers the family. Otherwise some \(X_H\)
is incomparable with \(X_E\), so the claim in both directions gives
\(Y_H=Y_E\). Every \(F\) with \(X_F=X_E\) likewise has \(Y_F=Y_H\).
For all other \(F\), minimality gives \(X_F\setminus X_E\ne\varnothing\),
so \(Y_E\subseteq Y_F\). Hence any member of \(Y_E\) covers the family.

Together with \(P\), this component covers \(\mathcal Q_3\),
contradicting the choice of \(\mathcal B\). To find a cover, compute
the bipartition and enumerate sets of at most eight boundary components
for each clique.
\end{proof}

Call an interior component \(F\) \emph{central} if its vertex in \(J\)
is adjacent to every other vertex of \(J\), that is, it is a universal vertex.
\begin{lemma}[Existence of a central component]\label{lem:center}
Let \(J\) be a connected \((P_4,K_{3,2})\)-free graph with \(\alpha(J)\ge3\).
Then \(J\) has a vertex \(F\) adjacent to every other vertex.
\end{lemma}
\begin{proof}
Every connected \(P_4\)-free graph of order at least two has a
partition into two nonempty sets complete to each other. To see this,
choose a vertex \(v\). If \(v\) is universal, take \(\{v\}\) as one part.
Otherwise, each component \(D\) outside \(N[v]\) has a nonempty neighborhood
\(N(D)\subseteq N(v)\). It is complete to \(D\), since an edge in \(D\)
between a neighbor and a nonneighbor of some vertex of \(N(D)\) would
give an induced \(P_4\) starting at \(v\). It is also complete to
\(N(v)\setminus N(D)\), or there would be an induced path \(d-x-v-y\)
with \(d\in D\), \(x\in N(D)\), \(y\in N(v)\setminus N(D)\).
The neighborhoods \(N(D)\) are nested: two incomparable ones give an
induced \(P_4\) via their respective exclusive vertices (which must be
adjacent) and one vertex from each corresponding component.
A smallest such neighborhood is therefore complete to its complement.

Apply this partition to \(J\).
An independent triple lies in one part; the other part is a clique,
since two nonadjacent vertices there form an induced \(K_{3,2}\) with
the triple. Every vertex of the clique is universal.
\end{proof}

For our dependency graph the two exclusions follow from
Lemma~\ref{lem:J} after exhausting the reductions of Section~\ref{sec:absorb}.
For a connected instance with \(\mathcal{C}\ne\varnothing\), both \(I\) and
\(J\) are connected; otherwise solve each connected component separately.
Directly enumerate triples and scan vertex degrees to test the two
conditions, without computing the independence number.

Lemmas~\ref{lem:small} and~\ref{lem:center} give two algorithmic alternatives. If \(J\) has no independent triple, obtain a constant-size cover and proceed to Sections~\ref{sec:cover}--\ref{sec:sat}. Otherwise process a central component as described next.
\section{Coloring a Central Component}\label{sec:center}

We now describe the main procedure \(\mainproc\).
Assume the instance is connected, the reductions of Section~\ref{sec:absorb}
no longer apply, and \(J\) contains an independent triple.
Lemma~\ref{lem:center} gives a central component \(F\) satisfying
\begin{equation}\label{eq:univ}
   \Gamma(C)\cap\Gamma(F)\ne\varnothing
   \qquad\text{for every }C\in\mathcal{C}\setminus\{F\}.
\end{equation}
Merging \(\Gamma(F)\) into one boundary component thus covers the remaining
interior. Lemma~\ref{lem:cover}, proved in Sections~\ref{sec:cover}--\ref{sec:sat},
supplies a polynomial-time procedure given a constant-size cover.
We aim for such a cover, recursing if the components missed by the
guaranteed merger contain an independent triple in \(J\).

\subsection{Covering Edges and Their Connectivity}

An edge \(xy\) of \(G[F]\) is a \emph{covering edge} if every boundary
vertex with a neighbor in \(F\) is adjacent to at least one of \(x,y\).
Let \(H_F\) be the spanning subgraph of \(G[F]\) formed by its
covering edges. A covering edge colored with 1 and 2 can merge
all of \(\Gamma(F)\). The next property helps handle the remaining
colorings. A complete tripartite graph consists of three nonempty
independent sets with all edges between distinct sets present.

\begin{prop}[Connectivity of covering edges]\label{prop:H}
If \(G[F]\) is 3-colorable and is not complete tripartite, then \(H_F\)
is connected.
\end{prop}

\begin{proof}
If an edge \(xy\) is not a covering edge, some \(a\in N_A(F)\) is nonadjacent to
both endpoints. By Lemma~\ref{lem:extension} and \PA{}, the component of
\(G[F\setminus N_F(a)]\) containing \(xy\) is a proper module of \(G[F]\).
Thus every edge with endpoints in no common proper module is a covering edge.

Distinct inclusion-maximal proper modules of \(G[F]\) are disjoint.
Indeed, if two such modules \(M,N\) intersect, their union is a module:
the adjacency of an outside vertex to their intersection determines its
adjacency to both modules. Maximality gives \(M\cup N=F\).
The sets \(M\setminus N,M\cap N,N\setminus M\) are nonempty.
The module properties imply \(uv\in E\iff uw\in E\iff vw\in E\) for
vertices \(u,v,w\) in the three sets, respectively. Varying one vertex
at a time shows that all edges between distinct sets are present or all
are absent. Connectivity forces the former. In any proper 3-coloring
the sets use disjoint nonempty subsets of \(\{1,2,3\}\), hence each is
independent. This makes \(G[F]\) complete tripartite, a contradiction.

Since \(F\) is nonsingleton after the reductions, the maximal proper
modules partition \(F\) into at least two sets. The quotient is connected,
with complete adjacency between neighboring modules. All edges between
distinct modules are covering edges, so these edges alone connect \(H_F\).
\end{proof}

Recognize the complete tripartite case by testing whether the complement
has exactly three components, each a clique. Otherwise construct \(H_F\)
and reject if disconnected.

\subsection{Color Choices on the Central Component}

A \emph{pattern} specifies the vertices of \(F\) assigned color 3 and
restricts the others to \(\{1,2\}\), avoiding branching on boundary
orientations. We distinguish the following possibilities.

\key{A covering edge receives colors 1 and 2}
Suppose \(G[F]\) is not complete tripartite and \(H_F\) is connected.
Try each covering edge \(xy\) and both assignments of 1 and 2 to its
endpoints, respecting their lists. Each vertex of \(N_A(F)\) is adjacent
to at least one endpoint, so its color is forced or the assignment fails.
Check feasibility of the resulting boundary orientations and use
Lemma~\ref{lem:extension} with singleton lists at \(x,y\) to test extension
to \(F\).

Save any successful extension, delete \(F\setminus\{x,y\}\), and move
\(x,y\) into \(A\) with the prescribed singleton lists. The edge \(xy\)
merges all of \(\Gamma(F)\) into one boundary component covering the
remaining interior by~\eqref{eq:univ}. Neither endpoint is adjacent to
the remaining interior, so \PA{} persists. Every solution fixes the
boundary orientations used in the test, permitting the saved extension
to be restored.

\key{No covering edge receives colors 1 and 2}
Under the same assumptions, every covering edge now has exactly one
endpoint colored 3. Thus \(H_F\) must be bipartite and its connectivity
gives two patterns, one for each side assigned color 3. Fix a covering
edge \(xy\); the endpoint restricted to \(\{1,2\}\) identifies the
pattern. When applying it, we check all edges of \(G[F]\), not only the
covering edges.

\key{The complete tripartite case}
Each part is monochromatic and the parts receive distinct colors.
Generate three patterns by choosing the part colored 3. The union of
the other two parts is connected and bipartite, with its orientation
undecided. No covering edges need be enumerated.

\subsection{Components Missed by a Pattern}

Let \(Y_m\) be the set assigned color 3 by pattern \(m\).
To identify a guaranteed merger, define a connected set
\(U_m\subseteq F\setminus Y_m\) as follows.
\begin{itemize}
\item For two patterns, take the singleton \(U_m=\{v\}\), where \(v\)
is the endpoint of the fixed covering edge restricted to \(\{1,2\}\).
\item For three patterns, take \(U_m=F\setminus Y_m\), the union of
the two parts restricted to \(\{1,2\}\).
\end{itemize}
Put \(S_m=\Gamma(U_m)\). Moving \(F\setminus Y_m\) to the boundary
merges \(S_m\) into a component containing \(U_m\); our analysis uses
only this guaranteed merger.

Define the set of interior components \emph{missed} by \(m\) as
\begin{equation}\label{eq:miss}
        M_m=\{C\in\mathcal{C}\setminus\{F\}:\Gamma(C)\cap S_m=\varnothing\}.
\end{equation}
For distinct patterns \(m,m'\), \(S_m\cup S_{m'}=\Gamma(F)\), by the
fixed covering edge in the two-pattern case and \(U_m\cup U_{m'}=F\)
in the three-pattern case. Thus \(M_m\cap M_{m'}=\varnothing\)
by~\eqref{eq:univ}.

If \(M_m\) has no independent triple, Lemma~\ref{lem:small} yields
a cover of constant size. The following example illustrates why
multiple patterns may require recursion.

\key{An example with two patterns requiring recursion}
Fix \(r\ge3\). Let \(G[W]\) consist of the disjoint edges \(xy\) and
\(u_iv_i\) for \(1\le i\le 2r\). Let \(A=\{a_1,\ldots,a_{2r}\}\) be independent.
Join \(a_i\) to \(u_i\) and to \(x\) if \(i\le r\), or to \(y\) otherwise.
The resulting tree has diameter seven, so it is \(P_9\)-free. It satisfies
\PA{} and~\eqref{eq:end}, with \(J\) a star centered at \(F=\{x,y\}\).
Each pattern misses \(r\) independent leaves and is feasible for
boundary lists \(\{1,2\}\) and interior lists \(\{1,2,3\}\).
The instance splits after either pattern.

The next lemma provides the bound needed for polynomial-time recursion.

\begin{lemma}[Independent sets missed by different patterns]\label{lem:miss}
Let \(m,m'\) be distinct patterns of the same central component in a reduced instance. If \(X\subseteq M_m\) and \(Y\subseteq M_{m'}\) are
independent sets in \(J\), then every vertex of \(X\) is adjacent to
every vertex of \(Y\), or there are no edges between \(X\) and \(Y\).
In particular, if \(|X|,|Y|\ge3\), then \(X\cup Y\) is independent.
\end{lemma}

\begin{proof}
Suppose \(C\in X\) is adjacent to \(D\in Y\) in \(J\) but not to
\(D'\in Y\). Choose \(R\in\Gamma(C)\cap\Gamma(D)\).
Both \(D,D'\) share a boundary component with \(F\) by~\eqref{eq:univ}.
Since they belong to \(M_{m'}\) and \(S_m\cup S_{m'}=\Gamma(F)\),
choose \(P\in\Gamma(D)\cap S_m\) and \(Q\in\Gamma(D')\cap S_m\).
As \(S_m=\Gamma(U_m)\), consecutive sets of
\[
                         C,\ R,\ D,\ P,\ U_m,\ Q,\ D'
\]
touch. The four interior sets lie in distinct interior components,
and \(C,D'\) are nonadjacent in \(J\). Furthermore,
\(\Gamma(C)\cap\Gamma(U_m)=\varnothing\) since \(C\in M_m\), and
\(\Gamma(D')\cap\Gamma(D)=\varnothing\) by independence of \(Y\).
Proposition~\ref{prop:ends} rules out this sequence.
Using \(U_m\) is essential: \(C\) shares a boundary component with \(F\).

Hence every vertex of \(X\) with a neighbor in \(Y\) is complete to
\(Y\), and symmetrically for \(Y\). A single edge therefore forces all
edges between the sets to be present. If \(|X|,|Y|\ge3\), three vertices
of \(X\) and two of \(Y\) then induce a \(K_{3,2}\), contrary to
Lemma~\ref{lem:J}.
\end{proof}

Put \(a_m=\alpha(J[M_m])\) for each pattern \(m\). Let \(\mathcal D\)
consist of the \emph{recursive patterns}, those with \(a_m\ge3\).
For these patterns, maximum independent sets of \(J[M_m]\) are pairwise
disjoint and their union is independent by Lemma~\ref{lem:miss}. Thus
\begin{equation}\label{eq:disjoint}
                       \sum_{m\in\mathcal D}a_m\le\alpha(J).
\end{equation}
Section~\ref{sec:proof} uses the inequality to bound the recursion tree.
The algorithm itself only tests for independent triples in \(M_m\).

\subsection{Transforming the Instance According to a Pattern}

Check that \(Y_m\) is independent and has color 3 in every list.
Color it with 3 and delete it. Move \(F\setminus Y_m\) to \(A\),
intersect its lists with \(\{1,2\}\), and keep all surviving edges.
Discard the pattern if any check fails, a list becomes empty, or
a boundary component has no feasible orientation.
The resulting instance represents exactly the feasible list colorings
consistent with \(m\), as surviving neighbors of \(Y_m\) avoid color 3.
Property \PA{} persists because the moved vertices have no neighbors
in the remaining interior.

For a nonrecursive pattern, use Lemma~\ref{lem:small} \emph{before}
the transformation to find at most \(k_0\) boundary components covering
\(M_m\). In the transformed instance, take the boundary components
containing them. If \(S_m\ne\varnothing\), also take the component
containing \(U_m\), covering every remaining interior component outside
\(M_m\); otherwise there are none outside \(M_m\).
The cover has size at most \(k_0+1\), so we use the bounded-cover procedure.

For a recursive pattern, call \(\mainproc\) once on the transformed
instance. Boundary orientations remain undecided; old boundary
components merge but never split.

\key{An example with three patterns}
In Figure~\ref{fig:star}, \(F=\{x,y,z\}\) is a triangle and
\(N(a_i)=\{z,u_i\}\). A longest induced path has seven vertices.
Assigning 3 to \(z\) misses all three leaves of \(J\); otherwise moving
\(z\) merges the boundary components and covers all leaves.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.04cm,y=.91cm]
\node[ig] (x) at (0,.57) {$x$};\node[ig] (y) at (0,-.57) {$y$};\node[ig] (z) at (1.22,0) {$z$};
\draw[wire] (x)--(z)--(y)--(x);
\foreach \i/\h in {1/1.12,2/0,3/-1.12}{
\node[bg] (a\i) at (2.7,\h) {$a_{\i}$};
\node[ig] (u\i) at (4.1,\h) {$u_{\i}$};
\node[ig] (v\i) at (5.35,\h) {$v_{\i}$};
\draw[wire] (z)--(a\i)--(u\i)--(v\i);}
\node[ig] (f) at (8,0) {$F$};
\foreach \i/\h in {1/1.12,2/0,3/-1.12}{
\node[ig] (c\i) at (10.15,\h) {$C_{\i}$};
\draw[wire] (f)--(c\i);}
\node[font=\small,text=dimink] at (2.65,-1.92) {Boundary and interior of \(G\)};
\node[font=\small,text=dimink] at (9.1,-1.92) {Dependency graph \(J\)};
\end{tikzpicture}
\caption{The central component is \(F=\{x,y,z\}\), and the leaves are
\(C_i=\{u_i,v_i\}\). Only the pattern assigning 3 to \(z\) misses
all three leaves.}\label{fig:star}
\end{figure}

\subsection{The Main Recursive Procedure}

The bounded-cover procedure needs a slightly more general guarantee for
its induction. An interior component \emph{requires coverage} if some
vertex has list \(\{1,2,3\}\).

\begin{lemma}[Solving instances with a bounded cover]\label{lem:cover}
Consider a \(P_9\)-free instance with a two-color boundary satisfying
\PA{}. Given \(\ell\) boundary components that cover all interior components
requiring coverage, one can decide feasibility and construct a coloring
when one exists in \(2^\ell n^{O(\ell+1)}\) time.
\end{lemma}

Denote the procedure of Lemma~\ref{lem:cover} by \(\boundproc\).
Calls from \(\mainproc\) cover all interior components with
\(\ell\le k_0+1\), so their running time is polynomial. Algorithm~\ref{alg:solve}
tests each edge assignment or pattern on a fresh copy of the reduced
instance, returning a successful coloring after reversing the reductions.

\begin{procedure}[!tbp]
\centering
\begin{minipage}{.97\linewidth}\small
\refstepcounter{procedure}
\label{alg:solve}
\algtitle{Algorithm \theprocedure\quad \(\mainproc(G,L,A,W)\)}
\noindent\textbf{Input.} A list-coloring instance with a two-color boundary satisfying \PA{}.\par
\noindent\textbf{Output.} A proper list coloring, or a report of infeasibility.\par
\begin{enumerate}[label=\arabic*.,leftmargin=1.9em]
\item For a disconnected graph, recursively solve each component and
combine the colorings if all succeed. If \(W=\varnothing\), test the
boundary orientations and return the result.
\item Apply the reductions of Section~\ref{sec:absorb} exhaustively.
Reject on a contradiction. If the graph splits or \(W=\varnothing\),
return to step 1.
\item Construct \(I,J\). If \(J\) has no independent triple, find a cover
by Lemma~\ref{lem:small} and return the result of \(\boundproc\).
\item Choose a central component \(F\) by Lemma~\ref{lem:center}.
If \(G[F]\) is complete tripartite, generate its three patterns and
go to step 6.
\item Construct \(H_F\) and reject if disconnected. Try each covering
edge and both assignments of 1 and 2 to its endpoints. For every
successful extension test, apply \(\boundproc\) with the merged boundary
component as the cover. Generate two patterns if \(H_F\) is bipartite,
and none otherwise.
\item Compute each \(M_m\) in the reduced instance before applying any pattern.
If \(J[M_m]\) has an independent triple, record \(m\) for step 7.
Otherwise find a cover of \(M_m\) by Lemma~\ref{lem:small}, apply \(m\) on
a fresh copy, and try \(\boundproc\) with the updated cover if the checks pass.
\item Apply each recorded pattern \(m\) and call \(\mainproc\) once if
the checks pass. Return a reconstructed coloring as soon as a trial in steps 5--7 succeeds; reject if none succeeds.
\end{enumerate}
\algend
\end{minipage}
\end{procedure}

The next three sections establish Lemma~\ref{lem:cover} without calling
\(\mainproc\). Section~\ref{sec:proof} then analyzes the full algorithm.
\section[Instances with a bounded cover]{Solving Instances with a Bounded Cover}\label{sec:cover}

We begin the proof of Lemma~\ref{lem:cover} and describe \(\boundproc\).
The \(\ell\) specified boundary components have at most \(2^\ell\)
combinations of orientations. Fixing their colors can leave many three-color
lists in the interior. We partition the graph and eliminate interior
components, recording constraints on the two-color vertices.
Sections~\ref{sec:match} and~\ref{sec:sat} handle the remaining interior vertices.

\subsection{Restricting Paths near a Fixed Component}

Let \(T_1,\ldots,T_\ell\) be the specified boundary components, which
we call the fixed components. For each choice of orientations, remove
these components, delete their colors from their neighbors' lists, and
retain their original adjacencies. Let \(A\) now denote the remaining
boundary and \(W\) the interior. We maintain the following induction conditions.
\begin{enumerate}
\item The fixed components \(T_i\) are connected, pairwise non-touching,
      properly colored from \(\{1,2\}\), and disjoint from the working graph,
      with no edges to \(A\). Adding them back gives a \(P_9\)-free graph.
      Condition \PA{} holds with a starting vertex in \(A\) or any \(T_i\)
      and the last three vertices in \(W\).
\item Every component of \(G[W]\) containing a three-color list touches some \(T_i\).
\end{enumerate}
The conditions hold initially by the choice of the cover and the
two-color boundary properties. Recursive calls inherit the fixed colors
and updated lists. They need only the two conditions above, even if some
interior components no longer touch the remaining boundary \(A\). For \(\ell=0\), all lists have size
at most two, so \sat{} suffices.

For \(\ell>0\), set \(T=T_1\) and define
\[
                    B=N_W(T),\qquad Z=W\setminus B.
\]
After propagation, restrict \(A,B,Z\) to the surviving vertices.
For \(b\in B\), all its neighbors in \(T\) have color \(3-d\) for some
\(d\in\{1,2\}\), leaving \(L(b)=\{d,3\}\). Put \(b\) into
\(B_d\), calling \(d\) its \emph{type}.

By \PA{}, every \(b\in B\) is complete to each component of \(G[Z]\)
that it touches: otherwise an edge \(uv\) of the component with only
\(u\) adjacent to \(b\), together with a neighbor \(t\in T\) of \(b\),
gives the forbidden induced path \(t-b-u-v\).

We seek a similar restriction for paths from \(B\) into \(A\cup Z\).
Joining two non-touching three-vertex paths through \(T\) may yield an
induced path on only eight vertices. Instead, we use pairs of paths
starting in one \(B_d\) to obtain families of pairwise touching sets
and apply Lemma~\ref{lem:game}.

For \(d\in\{1,2\}\), let \(\mathcal H_d\) consist of the unions of
the vertex sets of pairs of induced paths of the following form:
\begin{equation}\label{eq:forkpaths}
\begin{gathered}
                 b-u-v,\qquad b-u-w-z,\\
 b\in B_d,\quad u,v\in A\cup Z,\quad w,z\in A\cup Z\cup B_{3-d}.
\end{gathered}
\end{equation}
The paths share their first edge and may have \(v=w\); other edges
between paths are unrestricted. Each member has at most five vertices.

\begin{prop}[Pairwise touching path configurations]\label{prop:forkpaths}
For each \(d\in\{1,2\}\), the members of \(\mathcal H_d\) pairwise touch.
\end{prop}
\begin{proof}
Suppose two members do not touch, and denote the vertices of the
second by primed letters. All neighbors of \(b,b'\) in \(T\)
have color \(3-d\).

If \(b,b'\) have a common neighbor \(t\in T\), then \(t\) has no
neighbors in \(A\cup Z\) by construction or in \(B_{3-d}\) by type.
Thus \(z-w-u-b-t-b'-u'-w'-z'\) induces a \(P_9\).

Otherwise a shortest \(b,b'\)-path in \(G[T\cup\{b,b'\}]\) has at
least four edges, since its first and last vertices in \(T\) are distinct
and have the same color. Append the shorter paths: their added vertices have no
neighbors in \(T\), and the two members do not touch. The resulting
induced path has at least eight edges, a contradiction.
\end{proof}

For \(d=1\) and then \(d=2\), apply Lemma~\ref{lem:game} to the
inclusion-minimal members of \(\mathcal H_d\) until the family is
empty. Every member contains a minimal one, and vertex deletion
cannot create a new member. A previously nonminimal member that
survives still contains its original minimal subset.

Each minimal member has at most two vertices with three colors.
If \(w\in A\cup Z\), the longer path alone is a member (take \(v=w\)).
Here \(b\) has two colors and \(u,w\) cannot both lie in \(Z\), since
\(b\) is complete to each component of \(G[Z]\) it touches.
Otherwise \(w\in B_{3-d}\) and \(u\in A\). Indeed, if \(u\in Z\), a neighbor
\(t\in T\) of \(b\) gives an induced path \(t-b-u-w\) forbidden by
\PA{}, since \(w\) has no neighbor of color \(3-d\) in \(T\).
Now \(b,u,w\) all have two colors. Thus at most three rounds per
type suffice, by the same list-size argument as at the root.

Taking \(v=w\) in~\eqref{eq:forkpaths} gives
\begin{equation*}\tag{\(\mathrm{P}_B\)}\label{eq:pb}
 \text{There is no induced path } b-u-v-w
 \text{ with } b\in B,\quad u,v,w\in A\cup Z.
\end{equation*}
Lemma~\ref{lem:mixed} will use the stronger conclusion that both
\(\mathcal H_1\) and \(\mathcal H_2\) are empty.

\subsection{Decomposing the Remaining Graph into Rows and Columns}

To exploit \PA{} and \PB{}, call the components of \(G[A\cup Z]\)
\emph{rows} and those of \(G[B\cup Z]\) \emph{columns}.
Fix the unique row and column of each \(Z\)-vertex before further eliminations.

For a row \(R\), write \(B(R)=N_B(R)\).
It is \emph{pure of type \(d\)} if
\(\varnothing\ne B(R)\subseteq B_d\), and \emph{mixed} if
\(B(R)\) meets both \(B_1\) and \(B_2\).
Similarly, a column \(D\) is pure of type \(d\) if
\(\varnothing\ne D\cap B\subseteq B_d\), and mixed if it
contains vertices of both types.

The next proposition justifies recursion on rows without neighbors
in \(B\), with one fewer fixed component.

\begin{prop}[Coverage after propagation]\label{prop:persist}
A row \(R\) with \(B(R)=\varnothing\) is a separate connected subproblem
satisfying the induction conditions with the inherited colorings of
\(T_2,\ldots,T_\ell\).
\end{prop}
\begin{proof}
Such a row is a component of the working graph. Let \(C\) be an
interior component touching \(T_i\) before propagation, and put
\(U_i=C\cap N_W(T_i)\) at that time.
Each component \(D\) of \(G[C\setminus U_i]\) has a neighbor
\(b\in U_i\) by connectivity; by \PA{}, applied from a neighbor of
\(b\) in \(T_i\), the vertex \(b\) is complete to \(D\).

If a surviving interior component \(D'\subseteq C\) no longer
touches \(T_i\), it lies in one such \(D\), and its neighbor
\(b\) must have been deleted (otherwise it would belong to \(D'\)).
Whether fixed by a branch or by propagation, \(b\) was assigned a
color that is now absent from every list in \(D'\). Hence all these lists
have size at most two.
Thus the required coverage persists for components containing a
three-color list. Restricting to \(R\) cuts no interior edges, and
\(R\) has no neighbor in \(T_1\). The other conditions pass to induced subgraphs.
\end{proof}

Solve rows with \(B(R)=\varnothing\) independently by recursive
calls with inherited orientations. Keep the other rows and all of \(B\),
even vertices without neighbors in any row.

The following reductions replace interior vertices by unary or binary
color restrictions, including parity constraints (Section~\ref{sec:outline}).
Record constraints separately from graph edges and stop applying propagation.
Row and column memberships and original adjacencies retain their initial meaning.

\subsection{Eliminating Nonsingleton Components of \texorpdfstring{\(G[Z]\)}{G[Z]}}

Given a coloring of \(B(R)\), \PB{} and Lemma~\ref{lem:extension}
allow testing extension to \(R\). The following rules require only
constantly many extension tests per nonsingleton component of \(G[Z]\).

\key{A component adjacent to all of \(B(R)\)}
Suppose a nonsingleton component \(D\subseteq R\) of \(G[Z]\) touches
every vertex of \(B(R)\). These vertices are complete to \(D\), and the
ends of an edge in \(D\) force them to be monochromatic. For each common
color giving a proper list coloring of \(B(R)\), test extension to \(R\)
and save a successful extension. Remove \(R\), impose equality on
\(B(R)\), and allow only successful colors. All vertices of \(B(R)\)
lie in the same column through \(D\). If \(B(R)\) contains both
types, only color 3 is common to their lists, so unary restrictions suffice.

\key{The remaining rows}
Let \(R\) be a row to which the preceding rule does not apply.
For each nonsingleton component \(D\subseteq R\) of \(G[Z]\), choose
\(b\in B(R)\) with no neighbor in \(D\), put \(U=R\cap N(b)\), and let
\(K_D\) be the component of \(G[R\setminus U]\) containing \(D\).
Some \(g\in U\) touches \(K_D\) by connectivity of \(R\); it is complete
to \(K_D\) by \PB{} (otherwise \(b-g\) extends through an edge of
\(K_D\) to a forbidden path). Since \(g\notin D\) and has a neighbor
in \(D\), we have \(g\in A\).

Each vertex of \(A\) complete to \(D\), and each vertex of \(B\)
touching \(D\), must use the color of \(g\), as all are adjacent to
both ends of an edge in \(D\). A vertex \(a\in A\) touching but not
complete to \(D\) cannot belong to \(U\), by \PB{}; hence it belongs to
\(K_D\), is adjacent to \(g\), and uses the other color of \(\{1,2\}\).

Since \(g\) is complete to \(D\), reject the branch if \(G[D]\) is not
bipartite. Each choice of \(f(g)\) determines all external neighbor colors
of \(D\). Test both orientations of \(D\) in the remaining colors against
the lists and edges leaving \(D\). Store an extension for each feasible
choice of \(f(g)\), rejecting the branch if neither choice works.

Remove \(D\) and impose its restrictions. If \(D\) touches \(B_d\),
then \(g\) must use color \(d\). Enforce this choice and all the
resulting external neighbor colors by unary restrictions. If
\(D\) touches both types, the branch is infeasible. If \(D\) has no
neighbors in \(B\), restrict \(L(g)\) to the successful choices and
add parity constraints within \(A\cap R\) enforcing the required
equalities and inequalities with \(g\).
The restrictions characterize extendibility since distinct components of
\(G[Z]\) are non-touching. Surviving original edges remain constraints.

\subsection{Eliminating Singleton Components of \texorpdfstring{\(G[Z]\)}{G[Z]}}\label{sec:single}

For a remaining one-vertex component \(\{x\}\) of \(G[Z]\) (a \emph{singleton component}), write
\(S_x=N_A(x)\), \(Q_x=N_B(x)\), or simply \(S,Q\).

If \(\varnothing\ne Q\subseteq B_d\), the column of \(x\) is pure of
type \(d\). Indeed, for any \(t\in T\) touching the column, a shortest
path to \(x\) through the column has exactly two edges by \PA{},
with its middle vertex in \(Q\). Thus \(t\) has color \(3-d\).
Every \(B\)-vertex in the column has such a neighbor in \(T\).

\key{All neighbors have the same pair of colors}
If \(x\) is isolated, choose any available color. Otherwise, if its
neighbors all lie in \(A\) or one \(B_d\), assign \(x\) the color outside
their common pair if available. If not, impose equality on its
neighbors, allowing their common color only if the other color in the
pair belongs to \(L(x)\). Remove \(x\).

\key{Neighbors in both \(B_1\) and \(B_2\)}
Put \(Q_i=Q\cap B_i\) for \(i=1,2\).
The sets \(Q_1,Q_2\) are complete to each other: for nonadjacent
\(b\in Q_1,b'\in Q_2\), any neighbor \(t\in T\) of \(b\) gives the
forbidden induced path \(t-b-x-b'\), since the types have no common
neighbor in \(T\).
Both sets must be monochromatic: otherwise their union leaves no color
for \(x\). Table~\ref{tab:twotypes} gives the possibilities for their
colors \(c_1,c_2\) before considering \(L(x)\).

\begin{table}[htbp]
\centering\small

\begin{tabular}{@{}cccl@{}}
\toprule
\(c_1\)&\(c_2\)&\(f(x)\)& Additional restriction on \(S\)\\
\midrule
1 & 2 & 3 & None\\
1 & 3 & 2 & Every vertex uses 1\\
3 & 2 & 1 & Every vertex uses 2\\
\bottomrule
\end{tabular}
\caption{Possible extensions to a singleton \(x\) with neighbors in both \(B_1\) and \(B_2\).}\label{tab:twotypes}
\end{table}

Impose equality within each \(Q_i\) and forbid pairs \((c_1,c_2)\)
absent from the table or requiring a color outside \(L(x)\).
For each \(a\in S\), add the implications
\(c_2=3\Rightarrow f(a)=1\) and \(c_1=3\Rightarrow f(a)=2\).
These binary constraints allow us to remove \(x\) and reconstruct its
color from the table.

\key{Neighbors in \(A\) and one \(B_d\)}
Suppose \(S,Q\) are nonempty and \(Q\subseteq B_d\).
An edge in \(S\) forces \(f(x)=3\) and color \(d\) on \(Q\);
an edge in \(Q\) forces \(f(x)=3-d\) and color \(d\) on \(S\).
If either rule applies, check the forced colors and lists for consistency,
record unary restrictions, and remove \(x\).

Each remaining singleton has nonempty independent sets \(S,Q\),
with \(Q\subseteq B_d\) for some \(d\).
Let \(X\) consist of the vertices in these singleton components in pure rows.
The following property helps eliminate the singletons in mixed rows.

\begin{prop}[Adjacency around a singleton]\label{prop:complete}
Let \(x\) be a remaining singleton, in a pure or mixed row.
If \(b\in B\) touches its row, then \(b\) is adjacent to \(x\) or
complete to \(S_x\).
If \(a\in A\) touches its column, then \(a\) is adjacent to \(x\)
or complete to \(Q_x\).
\end{prop}
\begin{proof}
If \(b\) is nonadjacent to \(x\), a shortest path through its row
has exactly two edges by \PB{}; write it as \(b-p-x\) with
\(p\in S_x\). If \(b\) is nonadjacent to \(q\in S_x\), independence
of \(S_x\) makes \(b-p-x-q\) a forbidden induced path.
The column assertion follows symmetrically from \PA{} and the independence
of \(Q_x\).
\end{proof}

\begin{lemma}[Singletons in mixed rows]\label{lem:mixed}
Let \(x\) be a remaining singleton in a mixed row \(R\) with
\(Q_x\subseteq B_d\), and let \(D\) be its column.
Then \(S_x\) is complete to \(Q_x\), and \(D\cap X=\varnothing\).
\end{lemma}
\begin{proof}
Choose \(b'\in B_{3-d}\) touching \(R\). It has no neighbor in
the pure column \(D\) of type \(d\), so by
Proposition~\ref{prop:complete} it is complete to \(S_x\).
If \(b\in Q_x\) were nonadjacent to \(a\in S_x\), both
\[
                         b-x-a,\qquad b-x-a-b'
\]
would be induced paths whose union belongs to \(\mathcal H_d\), a
contradiction. This proves the first assertion.

Suppose \(y\in D\cap X\). Its row differs from \(R\), so any
\(a\in S_x\) touches \(D\) through \(x\) but is nonadjacent to \(y\).
By Proposition~\ref{prop:complete}, \(a\) is complete to \(Q_y\).
Choose \(q\in Q_y\subseteq B_d\). Since \(b'\) is nonadjacent to
\(x,q,y\) and \(a\) to \(y\), the two induced paths
\[
                         b'-a-x,\qquad b'-a-q-y
\]
give a member of \(\mathcal H_{3-d}\), a contradiction. An edge
\(xq\) affects neither path (Figure~\ref{fig:mix}).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.21cm,y=.88cm]
\node[bg] (b) at (0,0) {$b$};\node[ig] (x) at (1,0) {$x$};
\node[bg] (a) at (2,0) {$a$};\node[bg] (bp) at (3,0) {$b'$};
\draw[wire] (b)--(x)--(a)--(bp);
\node[font=\small,text=dimink] at (1.5,-1.22) {(a) Four vertices, \(ab\notin E(G)\)};
\node[bg] (cp) at (5,0) {$b'$};\node[bg] (ca) at (6,0) {$a$};
\node[ig] (cx) at (7,.69) {$x$};\node[bg] (cq) at (7,-.51) {$q$};
\node[ig] (cy) at (8,-.51) {$y$};
\draw[wire] (cp)--(ca)--(cx) (ca)--(cq)--(cy);
\draw[densely dashed,dimink] (cx)--(cq);
\node[font=\small,text=dimink] at (6.5,-1.22) {(b) Five vertices, \(xq\) optional};
\end{tikzpicture}
\caption{The contradictions in Lemma~\ref{lem:mixed}. In (a), the shorter path is a prefix of the longer one. In (b), the two paths share their first edge \(b'a\) but have different third vertices.}\label{fig:mix}
\end{figure}

For each remaining singleton \(x\) in a mixed row, \(S_x\) is
complete to \(Q_x\). As in the case of \(Q_1,Q_2\) above, both sets
must be monochromatic. Impose equality within each set and forbid
pairs of common colors that are equal or leave no available color for
\(x\). Save a feasible color for each allowed pair and remove \(x\).
By Lemma~\ref{lem:mixed}, these constraints concern rows and columns
disjoint from \(X\).

\subsection{The Instance after the Eliminations}\label{sec:interface}

It remains to color \(A\cup B\) and extend to the independent set
\(X\). Each \(x\in X\) retains its two nonempty neighbor sets and
belongs to a pure row and column of the same type \(d\).
The eliminations leave the following constraints.
\begin{enumerate}
\item Every parity constraint within \(A\) lies in one row, and
      within \(B_d\) in one column. This includes the equalities from
      removing an entire row, since the affected vertices touch the
      same component of \(G[Z]\).
\item In Table~\ref{tab:twotypes} the row and column are both mixed
      and hence disjoint from \(X\). In Lemma~\ref{lem:mixed} the row is
      mixed and the column is pure. The row is disjoint from \(X\) by
      definition, and the lemma proves that the column is also disjoint from \(X\).
      Original edges between \(B_1\) and \(B_2\) lie in mixed columns.
\item Apart from extension to \(X\), every constraint between vertices
      with different color pairs involving an \(A\)-vertex in a row
      meeting \(X\) or a \(B\)-vertex in a column meeting \(X\) arises
      from an original edge between \(A\) and \(B_d\) for the row or
      column type \(d\). The edge causes a conflict precisely when
      both endpoints use their common color \(d\).
\end{enumerate}

The next section groups these constraints and characterizes the use of
the common color \(d\).
\section{Local Colorings of Blocks}\label{sec:match}

We must now color the surviving vertices of \(A\cup B\) and extend the coloring to the independent set \(X\).

Every row and column meeting \(X\) is pure, of type \(d\in\{1,2\}\). The corresponding color pairs for \(A\) and \(B_d\) are \(\{1,2\}\) and \(\{d,3\}\). Call their common color \(d\) the \emph{shared color}, and the other color of each pair its \emph{private color} (\(3-d\) in the row and \(3\) in the column). These terms refer to the pairs before unary restrictions. We handle both types jointly because their choices may interact.

\subsection{Grouping the Two-Color Vertices}

Within each of \(A,B_1,B_2\), form a graph whose edges represent parity constraints, including inequalities for original edges. Call its components \emph{parity components}. Each lies in one original row or column by item~(1) of Section~\ref{sec:interface}. Test the two possible colorings of each component against its parity constraints and unary restrictions, rejecting if neither is feasible.

A vertex of \(A\cup B\) is \emph{participating} if it has a neighbor in \(X\). Group the parity components as follows.
\begin{itemize}
\item For each parity component without participating vertices, use a Boolean \emph{direction variable} to choose a feasible coloring.
\item For each row meeting \(X\), the union of its parity components in \(A\) containing participating vertices is a \emph{row block}. Similarly, define a \emph{column block} for each column meeting \(X\), using its parity components in \(B_d\). Each block inherits the type of its row or column.
\end{itemize}
The row and column assignments precede the eliminations of Section~\ref{sec:single}. Each \(x\in X\) has all its \(A\)-neighbors in one row block and all its \(B\)-neighbors in one column block. Say that \(x\) is \emph{incident with} these two blocks and that they \emph{share} \(x\).

Construct a bipartite graph \(K\) on the blocks, joining two blocks if they share a vertex of \(X\) or an original edge joins them. Write \(N_K(U)\) for the neighbors of \(U\) in \(K\). Call an original edge between \(A\) and \(B\) a \emph{cross edge}. Adjacent blocks have the same type: they either share a vertex of \(X\), or a cross edge from \(B_d\) forces the pure row to have type \(d\).

A nonparticipating vertex with a cross edge to a block is complete to its participating vertices, by applying Proposition~\ref{prop:complete} to each vertex of \(X\) in the corresponding row or column. If the nonparticipating vertex receives the shared color, all participating vertices of the block must therefore receive their private color.

\subsection{A Matching Among Blocks Using the Shared Color}

A block is \emph{active} if some participating vertex receives the shared color, and \emph{inactive} otherwise. The coloring of an inactive block, if feasible, is unique: each of its parity components contains a participating vertex with prescribed color.

Grouping the parity components ensures that the active blocks interact only in pairs.

\begin{prop}[Matching property]\label{prop:matching}
Let \(U\) be a row block and \(V\) an adjacent column block in \(K\). In every feasible coloring with both blocks active, any participating vertices \(p\in U\) and \(q\in V\) receiving their shared color satisfy
\begin{equation}\label{eq:same}
                  N_X(p)=N_X(q)\ne\varnothing .
\end{equation}
In particular, the subgraph of \(K\) induced by the active blocks has maximum degree at most one.
\end{prop}
\begin{proof}
Let \(R,D\) be the row of \(U\) and column of \(V\). By adjacency in \(K\), some \(a\in U\) touches \(D\). Choose \(y\in N_X(q)\subseteq D\). If \(ay\in E(G)\), then \(y\in R\), so \(q\) touches \(R\). Otherwise, Proposition~\ref{prop:complete} makes \(a\) adjacent to \(q\), again implying that \(q\) touches \(R\). Symmetrically, \(p\) touches \(D\).

Since \(p,q\) receive the same color, they are nonadjacent. If \(q\) were nonadjacent to some \(w\in N_X(p)\), Proposition~\ref{prop:complete} applied to \(q,w\) would give \(qp\in E(G)\). Thus \(N_X(p)\subseteq N_X(q)\); symmetry yields~\eqref{eq:same}. Two active neighbors of an active row block would force the same nonempty neighborhood in \(X\) into two distinct columns, a contradiction. The column-block case is symmetric.
\end{proof}

\subsection{Testing the Three Possible Local States}\label{sec:localtests}

Proposition~\ref{prop:matching} leaves three states for each block: inactive, isolated active, or paired with one active neighbor. Test each state and store a coloring for each success. The tests enforce all internal parity constraints and unary restrictions, using the prescribed private colors of participating vertices in any blocks assumed inactive. Section~\ref{sec:sat} verifies these assumptions and enforces the remaining cross edges.

\key{Test \(P(U)\) for an inactive block}
Assign every participating vertex its private color and check the uniquely determined coloring. Postpone extension to \(X\) until the opposite blocks are considered.

\key{Test \(S(U)\) for an isolated active block}
Assume all neighbors of \(U\) in \(K\) are inactive. Enumerate a participating vertex of \(U\) to receive the shared color. Each \(x\in X\) incident with \(U\) has a neighbor receiving the opposite block's private color. Thus its neighbors in \(U\) must be monochromatic, with the other color in their pair belonging to \(L(x)\). These equality and unary constraints can be checked in polynomial time; the test succeeds if any choice is feasible.

\key{Test \(D(U,V)\) for a pair of active blocks}
For \(UV\in E(K)\), assume all neighbors of either block outside the pair are inactive. Enumerate participating vertices \(p\in U,q\in V\) to receive the shared color \(d\), requiring \(N_X(p)=N_X(q)=Y\ne\varnothing\). By~\eqref{eq:same}, every participating vertex in either block with a different neighborhood in \(X\) must receive its private color. Enforce these restrictions and the cross edges between the blocks, together with the following extension conditions.
\begin{itemize}
\item Each \(x\in Y\) has neighbors receiving \(d\). If \(L(x)\) contains both private colors \(3-d\) and \(3\), add
\[
                 (f(a)\ne 3-d)\ \lor\ (f(b)\ne 3)
                 \qquad(a\in N_A(x),\ b\in N_B(x)).
\]
These clauses leave at least one private color available for \(x\). If \(L(x)\) contains exactly one private color, forbid that color on all neighbors; if neither, discard the choice of \(p,q\).
\item Every \(x\notin Y\) incident with either block has neighbors receiving only the two private colors, by the neighborhood restriction and inactivity outside the pair. Require \(d\in L(x)\).
\end{itemize}
Each choice of \(p,q\) yields a \sat{} instance, and the test succeeds if any choice is feasible.

Since \(X\) is independent, tests \(S,D\) suffice to extend these local colorings under their stated assumptions. If both blocks incident with \(x\in X\) are inactive, \(x\) must receive \(d\). We handle this case in the global formula below.
\section{Combining Local Colorings Using 2-SAT}\label{sec:sat}

To coordinate the local states, introduce a Boolean variable \(z_U\) for each block \(U\), with true meaning active. Retain the direction variables.

Directly enforcing the matching property from Proposition~\ref{prop:matching} would require clauses
\[
                         \neg z_U\lor\neg z_V\lor\neg z_{W'}
          \qquad (V,W'\in N_K(U),\ V\ne W'),
\]
with three literals. Instead, construct a 2-CNF formula \(\Phi\) of necessary conditions. We will show that a satisfying assignment with an inclusion-minimal set of active blocks satisfies the matching property.

\subsection{Cross Edges and Forced Activity}\label{sec:cross}

\key{Direction variables}
Include all unary and binary constraints involving only direction variables. By item~(3) of Section~\ref{sec:interface}, constraints between a vertex \(b\) controlled by a direction variable and a block \(U\) come from cross edges, so \(b\) is complete to the participating vertices of \(U\). Let \(d\) be the type of \(U\). Add
\[
                         (f(b)\ne d)\lor\neg z_U ,
\]
where \(f(b)\ne d\) is a literal or a Boolean constant. If test \(P(U)\) succeeds and its coloring assigns \(d\) to a neighbor of \(b\), then \(f(b)=d\) also conflicts with inactivity of \(U\). In this case require \(f(b)\ne d\). These clauses contain only negative activity literals. Use each block's type while retaining a common assignment of the direction variables.

\key{Blocks that must be active}
Let \(F_0\) contain each block \(U\) failing test \(P(U)\) and both endpoints of every edge \(UV\in E(K)\) whose two feasible inactive colorings conflict on a cross edge. Blocks of the first kind must be active. For the second kind, the conflicting edge has both endpoints receiving \(d\), hence neither endpoint is participating. If \(U\) were inactive, its inactive coloring would prevent \(V\) from being active, yet the two inactive colorings conflict. Symmetrically, \(V\) cannot be inactive. Add the unit clause \(z_U\) for every \(U\in F_0\).

\key{Activity implications and incompatible pairs}
For every ordered pair \((U,V)\) of adjacent blocks, if test \(P(U)\) succeeds and its coloring assigns the shared color \(d\) to a vertex adjacent to \(V\), this nonparticipating vertex prevents activity in \(V\) whenever \(U\) is inactive. Add
\begin{equation}\label{eq:imply}
                   z_V\ \Longrightarrow\ z_U .
\end{equation}
Let \(\mathcal I\) be the set of ordered pairs \((V,U)\) for which we add this implication. For every edge \(UV\in E(K)\) failing test \(D(U,V)\), Proposition~\ref{prop:matching} requires
\[
                        \neg z_U\lor\neg z_V .
\]

\subsection{Finding Partners for Forced Blocks}

For each \(U\in F_0\) and distinct \(V,W'\in N_K(U)\), add \(\neg z_V\lor\neg z_{W'}\) to enforce at most one active neighbor. If test \(S(U)\) fails, \(U\) needs a partner. When \(P(U)\) succeeds, membership in \(F_0\) already gives an adjacent forced block whose inactive coloring conflicts with that of \(U\).

If both \(P(U)\) and \(S(U)\) fail, we need a clause that requires an active neighbor of \(U\). The following proposition reduces the number of candidates to two.

\begin{prop}[Witnesses to forced activity]\label{prop:witness}
If test \(P(U)\) fails and each parity component in \(U\) has a feasible coloring, we can find at most two participating vertices of \(U\) such that every coloring satisfying its internal constraints assigns the shared color to at least one of them.
\end{prop}
\begin{proof}
Since \(P(U)\) fails, some parity component cannot assign the private color to all its participating vertices. If it has a unique feasible coloring, choose a participating vertex receiving the shared color. Otherwise its two feasible colorings are complementary. Choose two participating vertices with different colors (such vertices exist, since otherwise one coloring assigns them all the private color).
\end{proof}

For each \(U\) failing both \(P(U)\) and \(S(U)\), and each vertex \(p\) selected for \(U\) by Proposition~\ref{prop:witness}, choose \(x_p\in N_X(p)\) and let \(V_p\) be the other block incident with \(x_p\). Add
\[
                           \bigvee_p z_{V_p}.
\]
Indeed, \(U\) must be paired because both \(P(U)\) and \(S(U)\) fail. Some selected vertex \(p\) receives \(d\), so~\eqref{eq:same} identifies \(V_p\) as the partner.

\subsection{Excluding Incompatible Choices}

\key{Activity required by a neighbor}
Let \(U\notin F_0\) and \(V\in N_K(U)\cap F_0\). If \(U\) is active, \(V\) must be its partner. Add
\[
              \neg z_U\lor\neg z_{W'}
                   \qquad (W'\in N_K(U)\setminus\{V\}).
\]
Similarly, for every \((V,U)\in\mathcal I\), add
\[
              \neg z_V\lor\neg z_{W'}
                   \qquad (W'\in N_K(U)\setminus\{V\}).
\]
By~\eqref{eq:imply}, activity of \(V\) forces activity of \(U\), precluding any other active neighbor of \(U\).

\key{Vertices of \(X\) that cannot receive the shared color}
Consider a vertex \(x\in X\) shared by blocks \(U,V\) of type \(d\) with \(d\notin L(x)\). Add \(z_U\lor z_V\), since if both blocks are inactive, neighbors of \(x\) receive both private colors and \(x\) cannot be colored.

If \(U\) were paired with a block other than \(V\), Proposition~\ref{prop:matching} would make \(V\) inactive. By~\eqref{eq:same}, every participating vertex of \(U\) receiving \(d\) would share its neighbors in \(X\) with that other partner; none could be adjacent to \(x\). Thus \(x\) would again have no available color. Symmetrically for \(V\), exclude all other partners by adding
\[
\begin{aligned}
  \neg z_U\lor\neg z_{W'} &\qquad (W'\in N_K(U)\setminus\{V\}),\\
  \neg z_V\lor\neg z_{W'} &\qquad (W'\in N_K(V)\setminus\{U\}).
\end{aligned}
\]
If test \(S(U)\) fails, add \(z_U\Rightarrow z_V\), since activity of \(U\) requires a partner; if \(S(V)\) fails, add the reverse implication.

Apply these rules to every \(x\in X\) forbidding \(d\). Let \(F_X\) be the set of blocks incident with these vertices.

\subsection{Inclusion-Minimal Sets of Active Blocks}

Every clause has at most two literals, and every feasible coloring induces a satisfying assignment of \(\Phi\). For a satisfying assignment \(\sigma\), let
\[
                  Z(\sigma)=\{U:\sigma(z_U)=\mathrm{true}\}.
\]
This active set is \emph{inclusion-minimal} if no satisfying assignment has an active set properly contained in \(Z(\sigma)\). We next show why such a set suffices to reconstruct a coloring.

\begin{prop}[Reconstruction from an inclusion-minimal active set]\label{prop:minimal}
If \(\Phi\) is satisfiable, every satisfying assignment with an inclusion-minimal active set yields a feasible coloring of the current row and column instance. Such an assignment and coloring can be found in polynomial time.
\end{prop}
\begin{proof}
\key{Finding an inclusion-minimal active set}
In any order, tentatively add \(\neg z_U\) for each block \(U\), retaining it exactly when the augmented formula remains satisfiable. Return a satisfying assignment \(\sigma\) of the final formula. If another satisfying assignment had a strictly smaller active set under inclusion, it would satisfy the retained units and at least one rejected unit, contradicting the rejection of that unit. With \(h\) blocks, this uses at most \(h+1\) calls to \sat{}.

\key{Proving the matching property for the assignment}
Take a satisfying assignment with an inclusion-minimal active set and an active block \(U\). For \(U\in F_0\), the pairwise exclusions give at most one active neighbor. If \(S(U)\) fails, the conflict defining membership in \(F_0\) or the partner clause supplies one. For \(U\in F_X\), choose an incident \(x\) forbidding its shared color. Only the opposite block at \(x\) can be an active neighbor of \(U\), and the implication for \(x\) forces this neighbor if \(S(U)\) fails.

Otherwise, positive occurrences of \(z_U\) arise only in partner clauses for forced neighbors or implications in \(\mathcal I\). If \(U\) has no neighbor in \(F_0\), some \(z_V\Rightarrow z_U\) from \(\mathcal I\) must have a true antecedent; otherwise changing \(z_U\) to false preserves all clauses, contradicting inclusion-minimality. Thus \(U\) has either a forced neighbor or an active neighbor \(V\) with \((V,U)\in\mathcal I\). In both cases the corresponding clauses exclude every other active neighbor.

Consequently, the active blocks induce a disjoint union of isolated vertices and edges in \(K\). Every inactive block passes test \(P\), every isolated active block passes test \(S\), and each pair of active blocks joined by an edge passes test \(D\).

\key{Combining the local colorings}
Use the stored coloring from \(P(U)\) for an inactive block, \(S(U)\) for an isolated active block, and \(D(U,V)\) for an active pair. Color parity components without participating vertices according to the direction variables.

Cross edges between inactive blocks cannot conflict by the definition of \(F_0\). If exactly one block is active, any conflict would put the shared color on an endpoint in the inactive block, violating~\eqref{eq:imply}. Cross edges between active blocks have been tested by \(D\). For an edge from a direction variable's vertex \(b\) to a block \(U\), the binary clause in Section~\ref{sec:cross} excludes \(f(b)=d\) when \(U\) is active. If \(U\) is inactive, its coloring is unique and the corresponding unit restriction excludes every conflict. All constraints involving only direction variables are explicit in \(\Phi\).

Finally, color each \(x\in X\) independently. If both its blocks are inactive, the clauses ensure \(d\in L(x)\); otherwise, the relevant test \(S\) or \(D\) ensures an available color, since inactive participating vertices receive their prescribed private colors. Restore the eliminated singletons, components containing edges, and rows in reverse elimination order using their stored colorings.
\end{proof}

\subsection{The Bounded-Cover Procedure}

The following algorithm combines the local tests and formula with the recursion on rows having no neighbors in \(B\).

\begin{procedure}[!tbp]
\centering
\begin{minipage}{.97\linewidth}\small
\refstepcounter{procedure}
\label{alg:cover}
\algtitle{Algorithm \theprocedure\quad \(\boundproc\) with \(\ell\) specified boundary components}
\begin{enumerate}[label=\arabic*.,leftmargin=1.9em]
\item Enumerate the feasible orientations of \(T_1,\ldots,T_\ell\). For each choice, fix their colors, remove these sets, and delete their colors from their neighbors' lists.
\item If there are no remaining fixed components, solve by \sat{}. Otherwise use the first remaining fixed component \(T\), form \(B=N_W(T)\) and \(Z=W\setminus B\), and propagate.
\item Eliminate \(\mathcal H_1,\mathcal H_2\) in turn by branching on their inclusion-minimal members, obtaining \PB{}. Process each surviving branch separately.
\item Fix the rows and columns. Solve each row with no neighbors in \(B\) recursively from Step~2, omitting \(T\) from the fixed components and inheriting the other orientations. Discard the branch if any such row is infeasible.
\item Jointly handle the rows touching \(B\) and all surviving vertices of \(B\). Perform the eliminations of Section~\ref{sec:cover}. Form \(X\), the parity components, the blocks and \(K\). Run tests \(P,S,D\) and construct \(\Phi\), discarding the branch on a contradiction.
\item Solve \(\Phi\); if satisfiable, find an inclusion-minimal active set. Recover the coloring and combine it with the colorings of the independent rows. Return failure if all choices and branches fail.
\end{enumerate}
\algend
\end{minipage}
\end{procedure}

\begin{proof}[Proof of Lemma~\ref{lem:cover}]
After fixing the orientations, induct on the number of remaining fixed components. If none remain, all lists have size at most two, so \sat{} suffices. In the induction step, Lemma~\ref{lem:game} retains a branch consistent with each feasible coloring, and Proposition~\ref{prop:persist} ensures the induction hypotheses for every independent row with one fewer fixed component. On the rest, the eliminations preserve extendibility, and Proposition~\ref{prop:minimal} gives the equivalence with satisfiability of \(\Phi\). The subproblems share only previously fixed colors, so their colorings combine.

Across all blocks, the tests \(S\) enumerate at most \(n\) witnesses and the tests \(D\) at most \(n^2\) witness pairs, since the blocks are disjoint. Each choice generates only polynomially many constraints. The formula \(\Phi\) has polynomial size and at most \(n+1\) calls to \sat{} suffice to find an inclusion-minimal active set. There are at most three branching rounds for each type, hence \(n^{O(1)}\) branches per call. Each branch creates at most \(n\) disjoint recursive rows with one fewer fixed component. For some absolute constant \(b\), the running time with \(j\) fixed components remaining satisfies
\[
        T(0,n)\le n^b,\qquad
        T(j,n)\le n^b\bigl(1+nT(j-1,n)\bigr)\qquad(n\ge2).
\]
Induction gives \(T(j,n)\le n^{b+(b+2)j}\) for \(n\ge2\). The orientations are enumerated only once, so the resulting time bound is \(2^\ell n^{O(\ell+1)}\).
\end{proof}
\section{Proof of the Main Theorem}\label{sec:proof}

We combine the initial branching construction of Section~\ref{sec:branch}
with \(\mainproc\) and \(\boundproc\), proving correctness and bounding
the total running time.

\subsection{Correctness and Reconstruction}

The initial construction is applied to each input connected component,
and succeeds if each component has a successful branch. By
Lemma~\ref{lem:game} and the root replacement argument, this preserves
feasibility and allows reconstruction. It remains to verify
\(\mainproc\) on instances with a two-color boundary.

We induct on \((|\mathcal{C}|,|V(G)|)\) in lexicographic order. If the interior
is empty, test the boundary orientations. For a disconnected graph,
each connected component has a smaller induction parameter.
The reductions of Section~\ref{sec:absorb} preserve feasibility, support
reconstruction, and decrease \(|\mathcal{C}|\). Thus we may assume the instance
is connected and reduced. If \(J\) has no independent triple,
Lemmas~\ref{lem:small} and~\ref{lem:cover} solve the instance.
Otherwise, Lemmas~\ref{lem:J} and~\ref{lem:center} give a central
component \(F\).

Fix a proper list coloring. If \(G[F]\) is complete tripartite, the part
receiving color 3 determines one of the three patterns in Step~4 of Algorithm~\ref{alg:solve}.
Otherwise, Proposition~\ref{prop:H} guarantees that \(H_F\) is connected.
In this latter case, if a covering edge receives colors 1 and 2, the
algorithm tries the corresponding assignment in Step~5 of Algorithm~\ref{alg:solve}. The coloring
witnesses success of the extension test in Lemma~\ref{lem:extension}
and restricts to a solution of the instance passed to \(\boundproc\).
If no such edge exists in the coloring, then each edge of \(H_F\) has one
endpoint colored 3, so the coloring determines one of the two bipartite
patterns.

In either case involving a pattern, the selected pattern survives the
checks of Section~\ref{sec:center}. A nonrecursive pattern supplies the
cover required by Lemma~\ref{lem:cover}. A recursive pattern removes
\(F\) from the interior, so the induction hypothesis applies.

Conversely, in a covering-edge branch the fixed endpoints determine
the boundary orientations used in its extension test, so the saved
coloring of \(F\) can be restored. For a pattern \(m\), restore \(Y_m\)
with color 3. Reversing the reductions, propagations, and color
permutations recovers a proper list coloring of the input graph.

\subsection{Running Time}

\key{Bounding the recursion tree}
Let \(n\) be the number of input vertices. For each dependency graph \(J\),
define the potential
\[
                     \varphi(J)=\max\{0,\alpha(J)-2\},
\]
where \(\alpha(\varnothing)=0\).
Count a node of the recursion tree of \(\mainproc\) only when the
algorithm selects a central component \(F\). Each counted node has
positive potential. We show that its next counted descendants have
total potential at most \(\varphi(J)\).

The procedure \(\mainproc\) retains boundary vertices even when their
lists become singletons. Each reduction preserves the other interior
components and may merge boundary components without splitting them. Thus the dependency graph
retains all edges between surviving vertices, and its independence
number cannot increase. Splitting into connected subproblems gives
a disjoint union of dependency graphs, whose independence numbers add.
Since
\[
       \sum_i\max\{0,t_i-2\}\le\max\{0,\textstyle\sum_i t_i-2\}
       \qquad (t_i\ge0),
\]
neither reductions nor splits increase the sum of potentials.

For a counted node, let \(\mathcal D'\subseteq\mathcal D\) consist of
the recursive patterns passing the checks. For \(m\in\mathcal D'\), let
\(J_m\) be the dependency graph immediately after applying \(m\).
Recall that \(S_m=\Gamma(U_m)\) is the family of boundary components
merged via \(U_m\). The interior components outside \(M_m\) form a
clique in \(J_m\), all sharing the boundary component containing \(U_m\)
(the clique is empty if \(S_m=\varnothing\)).
With \(a_m=\alpha(J[M_m])\ge3\), we obtain
\[
   \alpha(J_m)\le\min\{\alpha(J),a_m+1\},\qquad
   \varphi(J_m)\le\min\{\varphi(J),a_m-1\}.
\]
There is only one transformed instance per pattern: boundary
orientations remain undecided. If \(|\mathcal D'|\le1\), the total
potential is at most \(\varphi(J)\). Otherwise, by~\eqref{eq:disjoint},
\begin{equation}\label{eq:sum}
   \sum_{m\in\mathcal D'}\varphi(J_m)
   \le \sum_{m\in\mathcal D'}(a_m-1)
   \le \alpha(J)-|\mathcal D'|
   \le \varphi(J).
\end{equation}
The claim now follows from the bound for reductions and splits.

Assign a counted node to level \(i\) if it has exactly \(i-1\) counted
ancestors. The sum of potentials at level 1 is at most \(n\), hence at
most \(n\) at every subsequent level. There are at most \(n\) counted
nodes per level and at most \(n\) levels, since every transition removes
an interior component. Therefore each initial call to \(\mainproc\)
has at most \(n^2\) counted nodes.

\key{Bounding the total work}
Each counted node tries at most \(2|E(G[F])|\) assignments to covering edges
and three patterns. Finding a cover for any resulting call to
\(\boundproc\) takes \(O(n^{10})\) time by enumerating the two clique covers separately. The call itself takes
\(2^\ell n^{O(\ell+1)}\) time by Lemma~\ref{lem:cover}, where
\(\ell\le k_0+1\) and \(k_0\) is the constant of Lemma~\ref{lem:small}.

Between a recursive pattern and its first counted descendants or
termination, at most \(n\) interior components are removed and there
are at most \(n-1\) splits into disjoint nonempty subproblems.
The intervening orientation checks, graph constructions,
independent-triple tests, and terminal calls to \(\boundproc\) take
polynomial time. The same holds before the first counted nodes of any
initial call, so \(\mainproc\) runs in polynomial time.

There are at most three recursive patterns per counted node, hence at
most \(3n^2\) intervals of reductions and splits in addition to the initial one. The
number of covering-edge trials is at most \(2n^2\binom n2\) per initial
call to \(\mainproc\).

The initial construction uses at most four branching rounds per root
and seven root replacements along a chain. Each round produces
polynomially many branches because the sample lengths in
Lemma~\ref{lem:game} are absolute constants. For clarity, let \(p(n)\) bound the work and number of branches
at a single root step, including calls to \(\mainproc\) on components
whose boundary is nonempty. A branch creates at most \(n\) further root steps on
disjoint components. With at most eight root steps on a chain, the total
work, including reconstruction, is polynomial. This proves the deterministic
\(n^{O(1)}\) running time.\hfill\qedsymbol
\section[Disjoint unions of paths]{A Consequence for Disjoint Unions of Paths}\label{sec:forest}

A \emph{linear forest} is a disjoint union of paths, possibly including
isolated vertices. The branching lemma of Section~\ref{sec:branch}
gives a reduction for any fixed forbidden linear forest to the case of
its largest path component.

\begin{theorem}\label{thm:forest}
Let \(H\) be a fixed nonempty linear forest, and let \(s\) be the
number of vertices in its largest component. \problem{List 3-Coloring} is
polynomial-time solvable on \(H\)-free graphs if and only if it is
polynomial-time solvable on \(P_s\)-free graphs.
\end{theorem}
\begin{proof}
Every \(P_s\)-free graph is \(H\)-free. For the converse, assume a
polynomial-time algorithm on \(P_s\)-free graphs. Let \(q\) be the
number of components of \(H\); the case \(q=1\) is immediate.
For \(q\ge2\), put \(t=q(s+1)-1\). Then
\[
                H\subseteq_{\rm ind} qP_s
                   \subseteq_{\rm ind} P_t,
\]
where \(\subseteq_{\rm ind}\) denotes induced subgraph containment
and \(qP_s\) is the disjoint union of \(q\) copies of \(P_s\).
For the second inclusion, omit one vertex between consecutive groups
of \(s\) vertices of \(P_t\). Thus an \(H\)-free graph is \(P_t\)-free
and contains at most \(q-1\) pairwise non-touching induced copies of \(P_s\).

\key{Generalizing the branching lemma}
Lemma~\ref{lem:game} extends to \(P_t\)-free graphs for any fixed
\(t\ge3\), and sets
of one to \(h\) uncolored vertices, for any fixed \(h\ge1\).
Shattering \(r=\lceil(t+1)/2\rceil\) vertices of one color class by
neighborhoods of another would produce an induced \(P_{2r-1}\)
and hence an induced \(P_t\).
For a prescribed color, the two remaining color classes give a
neighborhood trace bound \(B_t(m)=(\sum_{i=0}^{r-1}\binom mi)^2\).
Using \(B_t\) in \(P_R,P_C\) gives polynomials for fixed \(t,h\).
The last part of Appendix~\ref{app:sampling} supplies constant sample
lengths for \(\delta=1/(4h)\). The rest of the proof is unchanged.

\key{Reducing to a forbidden path}
After propagation, process \(j=q-1,q-2,\ldots,1\) in that order,
maintaining at most \(j\) pairwise non-touching induced copies of \(P_s\).
The vertex sets of all induced copies of \(jP_s\) pairwise touch,
since two non-touching members would give \(2j>j\) pairwise non-touching
copies of \(P_s\). Apply the generalized branching lemma with \(h=js\)
and update the family after each round. Deletions create no new members.
Each surviving member loses a list entry per round, and each vertex
loses at most one entry while remaining uncolored. Hence at most
\(js+1\) rounds remove all induced copies of \(jP_s\).

The total number of rounds is at most
\(\sum_{j=1}^{q-1}(js+1)=s q(q-1)/2+q-1\). Both this bound and the
size \(js\) of a member depend only on \(H\). Thus the families and branches can
be enumerated in polynomial time. Run the assumed polynomial-time
algorithm on each resulting \(P_s\)-free instance.
Every original list coloring survives in some branch, and the recorded
colors extend any branch solution to the original graph.
\end{proof}

\begin{cor}\label{cor:forest}
For every fixed nonempty linear forest \(H\) whose components each have at most
nine vertices, \problem{List 3-Coloring} on \(H\)-free graphs admits a deterministic
polynomial-time algorithm.
\end{cor}
\begin{proof}
For \(s\le9\), every \(P_s\)-free graph is \(P_9\)-free.
Apply Theorems~\ref{thm:main} and~\ref{thm:forest}.
\end{proof}
\section{Concluding Remarks}\label{sec:conclusion}

Extending our algorithm to \(P_{10}\)-free graphs remains open.
Two parts of the proof indicate the difficulty.
Proposition~\ref{prop:ends} starts with seven connected sets arranged
along a path and gains a vertex at each end.
Proposition~\ref{prop:forkpaths} combines a connection through a fixed
boundary component with paths of carefully chosen lengths at its ends.
Both constructions may produce an induced path on exactly nine
vertices, enough for a contradiction on \(P_9\)-free graphs but not
on \(P_{10}\)-free graphs. By Theorem~\ref{thm:forest}, any positive
result for \(P_{10}\)-free graphs would also extend to forbidden linear
forests whose largest component has at most ten vertices.

Reducing the running time is another direction for future work.
Appendix~\ref{app:degree} gives a rough estimate of the polynomial
running-time bound.
Lemma~\ref{lem:small} bounds the cover size by sixteen, and the
potential argument bounds the number of central components processed
per initial call to \(\mainproc\) by \(n^2\). The resulting exponent is
still large, mainly because of repeated sample enumeration in
Lemma~\ref{lem:game}. A direct way to find a smaller family of branches
with the same guarantees would improve the bound.

\section*{Statement on the Use of AI}
The proofs of the main results in this paper were developed with the
assistance of GPT 6.2 Sol and GPT 6.3 Astra. The author takes full
responsibility for the content of the paper.

\FloatBarrier
\clearpage\phantomsection

\clearpage
\appendix
\section{Minimax and Sampling}\label{app:sampling}

We prove the distributional alternative and the two sampling bounds
used in Lemma~\ref{lem:game}. The algorithm need not compute the
distributions.

\subsection{A Finite Minimax Alternative}

Let \(M\) be a finite real matrix with at least one row and one column
and let \(\delta\in\mathbb R\). Exactly one of the following holds.
\begin{enumerate}
\item There is a distribution on the rows under which every column has
expected entry at least \(\delta\).
\item There is a distribution on the columns under which every row has
expected entry strictly less than \(\delta\).
\end{enumerate}

\begin{proof}
Both statements cannot hold: independently drawing a row and a column
would give contradictory bounds on the expected entry.
Suppose the first statement fails. In the compact convex hull of the
row vectors, choose \(p\) minimizing
\[
                \sum_j\big(\max\{0,\delta-p_j\}\big)^2 .
\]
Let \(q_j=\max\{0,\delta-p_j\}\), so \(q\ne0\). For each row vector
\(r\), the one-sided derivative at \(p\) toward \(r\) is nonnegative.
Thus \(-2q\cdot(r-p)\ge0\), giving
\[
      q\cdot r\le q\cdot p
          =\delta\sum_j q_j-\sum_j q_j^2
          <\delta\sum_j q_j .
\]
Normalize \(q\) to obtain the desired distribution on the columns.
\end{proof}

\subsection{Two One-Sided Sampling Bounds}\label{app:one}

Let a family of subsets of a finite probability space have at most
\(P(m)\) distinct traces on any \(m\) points. Repeating a point in a
sample leaves this bound valid for traces on the sample positions.
We write \(\delta\in(0,1)\) for a mass threshold. All samples below
are independent draws with replacement.

\key{Hitting sets of mass at least \(\delta\)}
Some sample of \(s\) points meets every such set if, for some integer \(g\ge1\),
\begin{equation}\label{eq:sample}
             P(s+g)<\binom{s+g}{g}\delta^g .
\end{equation}
Indeed, if the first \(s\) draws miss such a set, select one missed
set using only these draws. The next \(g\) draws all land in it with
probability at least \(\delta^g\). On the other hand, randomly permute
the \(s+g\) draws, which preserves their law. For the joint event to
occur, the final \(g\) positions must be exactly one of the traces.
Its probability is at most \(P(s+g)/\binom{s+g}{g}\). Dividing by
\(\delta^g\) bounds the probability of a miss by a number below one.

\key{Limiting hits on sets of mass below \(\delta\)}
Some sample of \(t\) points meets every such set in fewer than \(a\)
positions if \(1\le a\le t\) and, for some integer \(j\ge1\),
\begin{equation}\label{eq:light}
             P(t+j)\binom{t}{a}<\binom{t+j}{a}(1-\delta)^j .
\end{equation}
If a set of mass below \(\delta\) occurs at least \(a\) times, choose
one such set after the first \(t\) draws. The next \(j\) draws all miss
it with probability at least \((1-\delta)^j\). After a random permutation,
a fixed trace of size at least \(a\) lies entirely in the first \(t\)
positions with probability at most \(\binom{t}{a}/\binom{t+j}{a}\),
by considering just \(a\) of its positions. A union bound over the
traces proves the assertion.

\key{Existence of constant lengths}
For fixed \(h\), take \(\delta=1/(4h)\). In~\eqref{eq:sample} set
\(s=8hg\), so \(\binom{s+g}{g}\delta^g\ge2^g\).
In~\eqref{eq:light} set \(j=t=2ha\). Then
\(\binom{2t}{a}/\binom{t}{a}\ge2^a\) and
\(2(1-\delta)^{2h}>1\) by Bernoulli's inequality.
Both bounds therefore hold for sufficiently large constants when
\(P\) is polynomial. Only the first \(s\) or \(t\) positions need
to be enumerated. The auxiliary draws serve solely in the proof.

\Needspace{37\baselineskip}
\section{An Explicit Running-Time Bound}\label{app:degree}
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}

For one family in Lemma~\ref{lem:game}, let \(h\) bound its set sizes and
\(r\) the number of three-color lists per set. Each of \(O(n^s)\) row
samples reduces \(r\) on every surviving set. Each of \(O(n^{ht})\)
column samples ends the rounds for this family or is discarded.
Thus \(O(n^{D_h(r)})\) branches suffice, where
\[
 D_h(-1)=0,\qquad D_h(r)=\max\{s+D_h(r-1),\,ht\}.
\]
Start with \((h,r)=(4,3)\) at a root or \((5,2)\) for each type in
\(\boundproc\). Decrease \(r\) after each row sample. In each line below
\(t=2ha\), and the left side divided by the right side is below \(3/4\)
in both \eqref{eq:sample} with \(P_C\) and \eqref{eq:light} with \(P_R\).
\begin{center}
\small
\begin{tabular}{@{}ccrrrrrrr@{}}
\toprule
\(h\)&\(r\)&\(\delta\)&\(s\)&\(g\)&\(a\)&\(t\)&\(j\)&\(D_h(r)\)\\
\midrule
4 & 0 & .045 & 3950 & 186 & 121 & 968  & 1720 & 3950\\
4 & 1 & .059 & 2900 & 181 & 212 & 1696 & 1897 & 6850\\
4 & 2 & .066 & 2550 & 180 & 288 & 2304 & 2059 & 9400\\
4 & 3 & .071 & 2300 & 175 & 364 & 2912 & 2214 & 11700\\
\midrule
5 & 0 & .036 & 6600 & 246 & 131 & 1310 & 2328 & 6600\\
5 & 1 & .047 & 4850 & 239 & 226 & 2260 & 2548 & 11450\\
5 & 2 & .053 & 4200 & 235 & 314 & 3140 & 2784 & 15700\\
\bottomrule
\end{tabular}
\end{center}

After \(i\) root replacements, \(a-u-v-w\) would extend the maintained
path to at least \(i+5\) vertices. Thus only four roots per chain can
require sampling. With two types at each of at most \(k_0+1=17\)
levels of \(\boundproc\), sample enumeration contributes
\[
             4D_4(3)+2\cdot17D_5(2)=580\,600
\]
to the exponent. The eight root steps and seventeen cover levels each
create at most \(n\) independent subproblems per branch. Section~\ref{sec:proof}
bounds the trials per initial \(\mainproc\) by \(O(n^4)\).
Local work per trial or sample fits in \(O(n^{12})\), including pairwise
comparisons of \(O(n^5)\) configurations, testing \(O(n^8)\) covers per
clique and checking \(O(n^2)\) witness pairs with \(O(n^3)\) clauses each.
Allowing a factor \(n\) for input components gives
\(580\,600+25+4+12+1=580\,642\), hence a conservative time bound of
\(O(n^{581\,000})\) for Theorem~\ref{thm:main}.
\end{document}